\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcounter{record}
\theoremstyle{plain}

\AtBeginEnvironment{recordtheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{recordlemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{recordcorollary}{\Needspace{4\baselineskip}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Independent terminal cuts and the volume of the holographic entropy cone}}
\title[Independent terminal cuts]{Independent terminal cuts and the volume of the holographic entropy cone}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
How far can every minimum terminal cut vary independently on one graph? With $k$ terminals and maximum cut value one, the full cone admits cubes of side $c/(k^2\log^2 k)$ and has no cube of side greater than $(2+o(1))/(k^2\log k)$. Its volume radius in the coordinate normalization lies between $c/(k^{3/2}\log k)$ and $C/k^{3/2}$. A fixed layer of size $s\le k/2$ admits width $c\sqrt{s}/k^2$ while all other coordinates stay fixed. We determine the sharp simultaneous width, both means of the widths and the optimal weighted sum on every interval of layers for the weighted majority chamber construction, allowing correlated and singular measures. In particular its common side has order $1/(k^2\log^2 k)$. For success probability $\rho$ and error $k^{-\alpha}$, $\alpha>3/2$, the sharp one-query message length is $(\rho(\alpha-3/2)+o(1))(2^{k-1}-1)\log_2 k$. We also determine the sharp signed decomposition constant for cardinality-dependent tables.
\end{abstract}
\maketitle
\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part-Entropy-Box]{Independent variation of every holographic entropy} & \pageref{part-Entropy-Box}\\
II. & \hyperref[part-Cut-boxes]{The size of the holographic entropy cone and the cost of a single cut query} & \pageref{part-Cut-boxes}\\
III. & \hyperref[part-Cut-layers]{Independent terminal cuts of a prescribed size} & \pageref{part-Cut-layers}\\
IV. & \hyperref[part-Terminal-boxes]{Independent terminal cuts across a range of sizes} & \pageref{part-Terminal-boxes}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\Needspace{14\baselineskip}
\begingroup
\def\theHsection{I.\arabic{section}}
\def\theHmaintheorem{I.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{I.\arabic{figure}}
\def\theHtable{I.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{I.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{I. Independent variation of every holographic entropy}{chapterI}
\phantomsection\label{part-Entropy-Box}
\markboth{Eren Ercan}{Part I}
\begin{center}
{\scshape Part I}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Independent variation of every holographic entropy\end{minipage}
\end{center}

\newcommand{\pglink}[1]{\hyperref[Entropy-Box:#1]{p.~\pageref*{Entropy-Box:#1}}}
\newcommand{\EE}{\mathbb E}
\newcommand{\FF}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}

\section{Independent cut values}

Let $G$ be a finite undirected graph with nonnegative weights and $k\ge 3$ labelled terminals. The value $h(S)$ is the minimum weight of a cut with exactly the terminals of $S$ on one side. Keep one coordinate for each nontrivial complementary pair, writing
\[
                  N=2^{k-1}-1,\qquad
                  \mathcal H_k=\{h:\max_S h(S)\le1\}.
\]
We use $\mathcal H_k$ only for tables realized by such graphs. Equivalently, designate a terminal as purifier and retain the nonempty sets avoiding it. This gives the unit box section of the holographic entropy cone on $k-1$ parties in the graph model \cite{bao,avis}. Avis and Hern\'andez-Cuenca \cite[Proposition 1]{avis} exhibit a basis of star tables, proving full dimension. We ask for the size of a box in which every entry can be prescribed simultaneously.

\begin{maintheorem}\label{Entropy-Box:full}
Let $L_k$ be the largest side of an axis-parallel cube in $\mathcal H_k$. For absolute positive constants $c,C$,
\begin{equation}\label{Entropy-Box:radius}
                \frac{c}{k^{5/2}}
                       \le L_k\le \frac{C}{k^2}.
\end{equation}
For the lower bound there are a symmetric table $h_0$ depending only on set size, one graph, and pairwise disjoint groups of hidden edges indexed by the $N$ complementary pairs. Independently choosing $\theta_S\in[0,1]$ for each pair gives
\[
                      h(S)=h_0(S)-l\,\theta_S
\]
where $l$ attains at least the left side of \eqref{Entropy-Box:radius}. Each varying weight is affine in its own parameter and stays between half and all of its initial weight. All other weights are fixed. Rational parameters admit rational weights, taking $l=1/(512k^2\lceil\sqrt k\rceil)$.
\end{maintheorem}

This also gives a single interior point with a quantitative bound for every valid inequality. With $b=h_0-(l/2)\mathbf 1$, every homogeneous inequality $a\cdot h\ge0$ valid on the cone satisfies $a\cdot b\ge(l/2)\|a\|_1$. Indeed choose the corner in the direction of $-\operatorname{sgn}a$. The maximum in the definition of $L_k$ exists. One can identify hidden vertices with identical memberships in a chosen minimizing shore for every mask, leaving at most $2^N$ hidden vertices. Weights can be capped at one without changing normalized minima. This realizes $\mathcal H_k$ as a continuous image of a compact box.

\begin{center}\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Entropy-Box:full]{Full dimension}&A fixed network realizes every point in a cube of inverse polynomial side.&\pglink{pf:full}\\
\hyperref[Entropy-Box:separated]{Prescribed sets}&Every separated family in the middle layer admits independent changes at a larger scale.&\pglink{pf:separated}\\
\hyperref[Entropy-Box:assign]{Edge weights}&Only the designated coordinate can benefit from a decrease in a given group of weights.&\pglink{pf:assign}\\
\hyperref[Entropy-Box:minority]{Small sides}&Imbalance protects all the masks outside one chosen layer, while the gain scales with the smaller side.&\pglink{pf:minority}\\
\hyperref[Entropy-Box:rate]{Exponential rate}&The logarithm of the number of independent queries is asymptotic to $k$ in base two at error $o(k^{-1/2})$.&\pglink{pf:rate}\\
\hyperref[Entropy-Box:bits]{Message length}&One query takes $\Theta(2^k\log(1/\epsilon))$ bits at $\epsilon\le k^{-3}$.&\pglink{pf:bits}\\
\bottomrule
\end{tabularx}\end{center}

Write $d_\pm(S,T)=\min(|S\triangle T|,k-|S\triangle T|)$. Except where the base is shown, logarithms are natural.

\begin{maintheorem}\label{Entropy-Box:separated}
For even $k$, let $\mathcal A$ be any collection of sets of size $k/2$ with $d_\pm(S,T)\ge\alpha k$ for distinct members, where $0<\alpha\le1/2$. The projection of $\mathcal H_k$ on these coordinates contains the full product of intervals
\[
                  \left[\frac12-\frac{c\alpha}{\sqrt k},
                                      \frac12\right].
\]
The same restrictions on the changes of edge weights hold as in Theorem~\ref{Entropy-Box:full}.
\end{maintheorem}

The construction begins with a star. We split its centre into vertices indexed by sign words, one sign for each chosen set. For a cut specified by a chosen set, separating words according to that sign will be optimal. For every other cut that needs to stay fixed, the words can all be assigned to the same side. To verify both assertions we must compare with every way of splitting the words. The proof expresses the contribution from the terminal edges as a sum over the edges of the word cube.

\section{A star with a variable centre}

Give terminal $a$ a spoke of weight $b_a\ge1$. For a sign vector $y\in\{-1,1\}^k$, the star has value
\[
                   H_b(y)=\frac12\left(\sum_a b_a-|\langle b,y\rangle|\right).
\]
Choose target signs $a^1,\ldots,a^n$ from distinct complementary pairs with $\langle b,a^i\rangle=0$. The letter $a$ alone denotes a terminal index. We will give each target a real vector $v^i$ with sign pattern $a^i$.

\begin{lemma}\label{Entropy-Box:assign}
Suppose $\|v^j\|_1=L_j$ and $0<\lambda_j\le L_j/2$. Require
\[
                 |\langle a^i,v^j\rangle|\le L_j-\lambda_j
                                    \qquad (i\ne j).
\]
There is a graph with independent parameters $0\le\theta_j\le1$ whose value at $a^i$ is
\[
                        H_b(a^i)-\theta_i\lambda_i R_i,\qquad
                        R_i\ge\frac{1}{16\lceil\|v^i\|_2\rceil}.
\]
Each parameter acts by affine changes of weights in a disjoint group of hidden edges within a factor two. All masks cost at most $H_b(y)$. A mask $y$ keeps value $H_b(y)$ if some $y'\in\R^k$ satisfies
\begin{equation}\label{Entropy-Box:off}
       \|y-y'\|_1\le|\langle b,y\rangle|,\qquad
       |\langle y',v^j\rangle|\le L_j-\lambda_j\quad\text{for every }j .
\end{equation}
The construction is rational for rational data and parameters.
\end{lemma}

\begin{proof}\phantomsection\label{Entropy-Box:pf:assign}
Let $K=\{g:\|g\|_1\le k\}$ and $V$ its volume. Use uniform probability measures $\mu$ in $K$ and $\nu$ on its boundary with respect to surface area. For Lipschitz functions $F$ we have
\begin{equation}\label{Entropy-Box:boundary}
       \EE_\nu[(\operatorname{sgn}g_a)F(g)]
                              =\EE_\mu \partial_a F(g).
\end{equation}
Indeed on a facet the outward unit normal is $\operatorname{sgn}(g)/\sqrt k$. The distance of every facet from zero is $\sqrt k$. Summing pyramid volumes gives total area $\sqrt k\, V$. This proves \eqref{Entropy-Box:boundary} by the divergence theorem, or by integrating on line segments parallel to the $a$th axis.

Put $B_j=4\lceil\|v^j\|_2\rceil$. Let $p_j(g)$ be $(1+\langle v^j,g\rangle/B_j)/2$ clipped to $[0,1]$. Draw conditionally independent signs $X_j$ with plus probabilities $p_j(g)$. Make one vertex for each word $w$ and join terminal $a$ to it by weight
\[
          \EE_\nu[(b_a+\operatorname{sgn}g_a)\Pr(X=w\mid g)] .
\]
The weights are nonnegative and sum at each terminal to $b_a$. Put $s(w)\in\{-1,1\}$ for the side of a word vertex and $F(g)=\EE[s(X)\mid g]$. For the moment write the cost of terminal edges alone as
\begin{equation}\label{Entropy-Box:terminal}
  \tfrac12\sum_a b_a-\tfrac12\EE_\nu\left[
            (\langle b,y\rangle+\langle y,\operatorname{sgn}g\rangle)F(g)\right].
\end{equation}
A constant assignment of word signs on the better side gives $H_b(y)$.

For the cube edge over $w$ off coordinate $j$, put $\partial_j s(w)=s(+,w)-s(-,w)$ and
\[
     r_{jw}=\frac1{2B_j}\EE_\mu\left[
       \ind_{\{|\langle v^j,g\rangle|<B_j\}}\Pr(X_{-j}=w\mid g)\right].
\]
Differentiating the multilinear expression for $F$ in the probabilities and applying \eqref{Entropy-Box:boundary} gives for every $y'\in\R^k$
\begin{equation}\label{Entropy-Box:field}
          \EE_\nu[\langle y',\operatorname{sgn}g\rangle F(g)]
           =\sum_{j,w} r_{jw}\langle y',v^j\rangle\,\partial_j s(w).
\end{equation}
The sum $R_j=\sum_w r_{jw}$ is the probability of the indicated slab divided by $2B_j$. By sign symmetry the mixed second moments of $g$ vanish. Integration of the section volumes gives $\Pr_\mu(|g_a|>t)=(1-t/k)^k$ for $0\le t\le k$, so $\EE_\mu g_a^2=2k^2/((k+1)(k+2))<2$. The slab has probability at least $1/2$ by the second moment bound. This proves the estimate for $R_j$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[MidnightBlue!5] (0,0) rectangle (7.12,4.95);
\fill[BurntOrange!8] (7.32,0) rectangle (14.72,4.95);
\node[MidnightBlue] at (3.56,4.55){\textbf{From the boundary to the interior}};
\begin{scope}[shift={(3.54,2.5)}]
\fill[white] (0,1.65)--(1.65,0)--(0,-1.65)--(-1.65,0)--cycle;
\begin{scope}
\clip (0,1.65)--(1.65,0)--(0,-1.65)--(-1.65,0)--cycle;
\fill[MidnightBlue!18] (-2,1.38)--(-2,2.62)--(2,-1.38)--(2,-2.62)--cycle;
\foreach \y in {-.62,.62}{\draw[dashed,MidnightBlue] (-2,2+\y)--(2,-2+\y);}
\end{scope}
\draw[MidnightBlue,thick] (0,1.65)--(1.65,0)--(0,-1.65)--(-1.65,0)--cycle;
\draw[BrickRed,very thick] (0,1.65)--(1.65,0);
\draw[->,BrickRed,thick] (.825,.825)--(1.39,1.39) node[right]{$(+,+)$};
\draw[->,MidnightBlue,thick] (-.825,-.825)--(-1.39,-1.39) node[left]{$(-,-)$};
\end{scope}
\node at (3.56,.39){only the shaded slab contributes to $r_{jw}$};
\node[MidnightBlue] at (11.02,4.55){\textbf{A single cube edge}};
\foreach \x/\lab in {8.12/0,10.67/{L-\lambda},13.65/L}{
\draw[gray] (\x,2.51)--(\x,2.83);
\node at (\x,2.21){$\lab$};}
\draw[->] (8.04,2.67)--(14.14,2.67);
\draw[line width=3pt,MidnightBlue] (8.12,2.67)--(10.67,2.67);
\draw[line width=3pt,BrickRed] (10.67,2.67)--(13.65,2.67);
\node at (9.33,3.31){other masks};
\node at (12.27,3.31){edge weight};
\node at (11.02,1.4){the target reaches $L$};
\node at (11.02,.63){the weight can fall by $\lambda$};
\end{tikzpicture}
\caption{The normal on each facet has a sign in every coordinate, up to a common factor. Identity \eqref{Entropy-Box:field} converts the terminal contribution to edge differences. In units of $r_{jw}$ the target can save $L_j$ by crossing the edge, while another target can save at most $L_j-\lambda_j$.}
\end{figure}

Give edge $(j,w)$ weight $r_{jw}(L_j-\theta_j\lambda_j)$. It pays half this weight times $|\partial_j s(w)|$. For $y=a^i$, the constant field $\langle b,y\rangle$ vanishes. In \eqref{Entropy-Box:field} take $y'=y$. All contributions with $j\ne i$ are covered by their edge costs. The saving in direction $i$ is at most $\theta_i\lambda_i R_i$. The assignment $s(w)=w_i$ attains this and pays for no other direction.

For \eqref{Entropy-Box:off} split the field in \eqref{Entropy-Box:terminal} as
\[
     \langle b,y\rangle+\langle y-y',\operatorname{sgn}g\rangle
                       +\langle y',\operatorname{sgn}g\rangle .
\]
The first two terms together have constant weak sign, by the first inequality of \eqref{Entropy-Box:off}, and mean $\langle b,y\rangle$. Their best possible contribution is attained by a constant assignment. All savings in the third term are covered by edge costs by \eqref{Entropy-Box:field} and the second inequality. This proves preservation.

For rational data, the clipping hyperplanes and orthants divide the polytope and each facet into rational polytopes on which the integrands are polynomials with rational coefficients. Triangulation and integration on simplices give rational volume averages. On the facets, projection along a coordinate axis removes the common surface factor $\sqrt k$, so the normalized surface averages are rational as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Entropy-Box:separated}]\phantomsection\label{Entropy-Box:pf:separated}
Use $b=\mathbf 1$, $v^j=a^j$, $\lambda_j=\alpha k$. Then $L_j=k$, the off-diagonal inner products are at most $(1-2\alpha)k$ in magnitude and $R_j\ge c/\sqrt k$. Divide by $k$ and restrict the parameter intervals to a common length. The constant assignment bounds all entries by $1/2$.
\end{proof}

\section{All complementary pairs}

A target with a small side of size $q$ should cost only $O(\sqrt q)$ in the denominator of the saving. In the next lemma most entries of $v^j$ are small when $q$ is small. A mask differing only at one of those entries might then benefit from the wrong edge. The first inequality in \eqref{Entropy-Box:off} is what rules this out.

\begin{lemma}\label{Entropy-Box:minority}
Fix $1\le q\le k/2$ and terminal $p$. Put $b_p=1+k-2q$ and $b_a=1$ elsewhere. One can independently lower the star values for all pairs having a side of size $q$ containing $p$ by any amounts between zero and $1/(128\sqrt q)$, keeping every other value fixed.
\end{lemma}
\begin{proof}\phantomsection\label{Entropy-Box:pf:minority}
Use as targets all sets $A$ of size $q$ containing $p$, with sign positive on $A$. These are balanced in the given weights. Use $\lambda_A=1/2$ and
\[
               v^A=2(\ind_A-(q/k)\mathbf 1),\qquad
               L_A=4q(1-q/k),\qquad \|v^A\|_2\le2\sqrt q .
\]
A different target misses a member of $A$ and agrees at $p$. Since $v^A$ has magnitude at least one on $A$, its inner product with the other target lies between $-L_A+2$ and $L_A-2$.

Orient any other pair so that its positive side $B$ contains $p$. If $|B|<q$, the same argument works with $y'=y$. For $s=|B|>q$ the imbalance is $2(s-q)$. Decrease every positive entry of $y$ by
\[
                        \beta=\min(1/2,2(s-q)/s)
\]
to obtain $y'$. This spends at most the imbalance. Agreement at $p$ keeps the inner product above $-L_A+1$. Missing a member of $A$ keeps it below $L_A-1$. If $A\subseteq B$, the decrease on $A$ alone gives a deficit from $L_A$ of at least $\beta q\ge1/2$, since $s\ge q+1$. Thus \eqref{Entropy-Box:off} applies to every remaining mask. The claimed interval follows from Lemma~\ref{Entropy-Box:assign} since $\lceil\|v^A\|_2\rceil\le3\sqrt q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Entropy-Box:full}]\phantomsection\label{Entropy-Box:pf:full}
For every $q$ and $p$ in Lemma~\ref{Entropy-Box:minority} include one such graph with multiplier $1/\lfloor\sqrt q\rfloor$. Identify only the terminals. A complementary pair of smaller size $q$ occurs exactly $q$ times when $2q<k$ and $k$ times when $2q=k$. No other graph changes its value. Thus every pair has available decrease at least $1/128$ before normalization, and the changes can be made independently. The sum of the maxima is bounded by
\[
          k^2\sum_{q\le k/2} 1/\lfloor\sqrt q\rfloor \le 4k^{5/2}.
\]
Divide by $M=4k^2\lceil\sqrt k\rceil$ and take the common interval of length $1/(128M)$. At zero parameters the sum of the star tables is symmetric. Parameters in different copies for one coordinate can be scaled linearly to give exactly the desired total change.

For the upper bound use submodularity, which follows by intersecting and uniting optimal shores. If a box has centre $f$ and side $l$, average its translates by terminal permutations to obtain a box with centre $f_s$ depending only on cardinality $s$. Convexity follows by adding graphs on disjoint hidden sets after scaling. For $k\ge4$, apply the elementary submodular inequality to two $s$-sets differing by one exchange. Lower the two entries on the left by $l/2$ and raise the intersection and union entries by $l/2$ when nonconstant. The left entries are distinct up to complement and neither occurs on the right. Thus
\[
                2f_s-f_{s-1}-f_{s+1}\ge 3l/2 \quad(1\le s< k).
\]
Since $f_0=f_k=0$, subtracting $(3l/4)s(k-s)$ leaves a concave sequence with zero endpoints. Hence $1\ge f_{\lfloor k/2\rfloor}\ge (3l/4)\lfloor k^2/4\rfloor$. Increasing the absolute constant covers $k=3$.
\end{proof}

\section{One requested entropy}
Write $d_t(k)$ for the largest number of masks with thresholds such that every labelling by signs can be realized by a single table in $\mathcal H_k$, each entry on the indicated side of its threshold by at least $t$. Let $R_\epsilon(k)$ be the worst-case bit length of a message about the graph, sent before a mask is given to the receiver. Require an answer within additive error $\epsilon$ with probability at least $2/3$ for each graph and mask.

\begin{corollary}\label{Entropy-Box:rate}
For every sequence $t_k>0$ with $t_k\sqrt k\to0$ one has
\[
               \log_2 d_{t_k}(k)=(1-o(1))k.
\]
In particular, if also $\log\log(1/t_k)=o(k)$ then $\log_2 R_{t_k}(k)=(1-o(1))k$.
\end{corollary}
\begin{proof}\phantomsection\label{Entropy-Box:pf:rate}
Use the largest even number $m\le k$ of terminals. For any fixed $0<\alpha<1/2$, greedy selection from the middle layer gives at least
\[
        \binom{m}{m/2}\Big/\left(2\sum_{j\le\alpha m}\binom mj\right)
                  \ge 2^{(1-h_2(\alpha))m-O(\log m)}
\]
sets separated up to complement, with $h_2$ binary entropy. Theorem~\ref{Entropy-Box:separated} gives margin $2t_k$ eventually. Take the lower limit and let $\alpha$ tend to zero. The reverse bound follows by counting complementary pairs. For the message lower bound use independent uniform signs. Thresholding the estimate recovers each sign with error at most $1/3$. Its conditional entropy given the message and public coins is at most $h_2(1/3)$ bits. Conditional subadditivity proves a linear bit lower bound in the number of signs. Rounding all entries gives the stated upper rate.
\end{proof}

\begin{maintheorem}\label{Entropy-Box:bits}
Uniformly for all sufficiently large $k$ and $0<\epsilon\le k^{-3}$,
\[
                     R_\epsilon(k)=\Theta(2^k\log(1/\epsilon)).
\]
The lower bound holds for randomized messages with public coins. It also holds when the input is a simple unweighted graph with one common scale given to the decoder.
\end{maintheorem}
\begin{proof}\phantomsection\label{Entropy-Box:pf:bits}
Choose $q=1+\lfloor l/(4\epsilon)\rfloor$ values of spacing $4\epsilon$ in each interval of Theorem~\ref{Entropy-Box:full}. Since $l\ge c k^{-5/2}$ we have $\log q\ge c'\log(1/\epsilon)$ throughout the stated range for large $k$. Choose the $N$ symbols independently and uniformly. Each symbol is recoverable with error probability at most $1/3$. Given the message and public coins use the best deterministic decision for the symbol. Revealing whether it was correct bounds the remaining entropy by $1+(\log_2 q)/3$ bits per symbol. The message therefore carries $\Omega(N\log q)$ bits even allowing variable lengths, since the number of messages of length at most $b$ is below $2^{b+1}$. Rounding all entries proves the upper bound.

For the finite family just used, round weights down to a common rational grid with total change below $\epsilon/4$ per graph. All minima change by at most this much, leaving the nearest-symbol decisions valid. Clear denominators simultaneously. Replace an edge of integer weight $j$ by $j$ internally disjoint paths of length two with fresh middle vertices. Each path costs one precisely when its ends differ after the middle vertex is optimized. Dividing by the common denominator proves the last claim.
\end{proof}

The possibility $L_k\asymp k^{-2}$ is excluded by the cardinality budget in Part~II. The separated-list construction above has a different advantage. It gives almost the full exponent in the number of selected coordinates throughout the regime $\epsilon\sqrt k\to0$.

\clearpage
\endgroup
\begingroup
\def\theHsection{II.\arabic{section}}
\def\theHmaintheorem{II.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{II.\arabic{figure}}
\def\theHtable{II.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{II.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{II. The size of the holographic entropy cone and the cost of a single cut query}{chapterII}
\phantomsection\label{part-Cut-boxes}
\markboth{Eren Ercan}{Part II}
\begin{center}
{\scshape Part II}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries The size of the holographic entropy cone and the cost of a single cut query\end{minipage}
\end{center}

\newcommand{\HH}{\mathcal H}
\newcommand{\EE}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}

\section{A logarithmic budget across all sizes}

In a finite undirected graph with nonnegative edge weights, designate $k$ vertices as terminals. Let $h(S)$ be the minimum cost of a shore containing precisely the terminals in $S$. All other vertices are free. Identify complementary sets, omit the constant cut and write
\[
        N=2^{k-1}-1,\qquad
        \HH_k=\{h:\max_S h(S)\le1\}\subseteq\mathbb R^N ,
\]
where the tables in this definition range over all such graphs. This is the normalized graph model of the holographic entropy cone on $k-1$ parties, with the purifier counted among the $k$ terminals. Avis and Hern\'andez-Cuenca \cite[Proposition 1]{avis} give a basis of stars. We ask how far the entries can vary independently and how much information must be retained about them.

Let $L_k$ be the largest side of an axis-parallel cube in $\HH_k$ and let $V_k=\operatorname{vol}_N(\HH_k)^{1/N}$. The set is convex by summing graphs with disjoint hidden parts. It is compact since one may select one minimizing shore per coordinate, identify vertices with identical memberships, combine parallel edges and cap weights at one. Identification preserves the chosen shores, and a cut affected by capping has cost at least one. There is thus a uniform finite bound on the graph order for fixed $k$.

\begin{maintheorem}\label{Cut-boxes:th:vol}
With absolute constants and natural logarithms,
\[
 \frac{c}{k^2\log^2(2k)}\le L_k\le\frac{2+o(1)}{k^2\log k},
 \qquad \frac{c}{k^{3/2}\log(2k)}\le V_k\le\frac{C}{k^{3/2}}.
\]
The first lower bound is attained up to its constant on one graph of order $2^{O(k^2)}$. The upper corner is permutation invariant. Terminal incidences stay fixed and each cut has its own group of hidden edges varying within a factor two. The same shores minimize throughout.
\end{maintheorem}

Write $R_{\epsilon,\rho}$ for the minimum worst-case message length in bits when a decoder must answer one requested coordinate within additive error $\epsilon$ with probability at least $\rho$ on each input and query. The query is specified after encoding. Public randomness is permitted. There is no restriction on computation time.

\begin{maintheorem}\label{Cut-boxes:th:sketch}
For fixed $0<\rho\le1$ and $\alpha>3/2$,
\[
         R_{k^{-\alpha},\rho}=(\rho(\alpha-3/2)+o(1))N\log_2 k .
\]
For fixed rational $\rho$, uniformly for $0<\epsilon\le k^{-3/2}$, put $t=\lceil\rho N\rceil$ and $J=\log_2(1/(\epsilon k^{3/2}))$. Then
\[
 tJ-t\log_2\log(2k)-O_\rho(N)\le R_{\epsilon,\rho}\le tJ+O_\rho(N).
\]
If $\epsilon k^{3/2}\to\infty$, deterministic cost is $o(N)$. All upper bounds hold for arbitrary symmetric submodular tables vanishing at the empty set with range in $[0,1]$. The upper bounds need only private coins and at $\rho=1$ are deterministic.
\end{maintheorem}

\begin{center}\small
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
A full cube & Theorem~\ref{Cut-boxes:th:vol}, Sections~\ref{Cut-boxes:sec:chamber}--\ref{Cut-boxes:sec:budget}. One hyperplane per coordinate controls its width.\\
One requested cut & Theorem~\ref{Cut-boxes:th:sketch}, Section~\ref{Cut-boxes:sec:cost}. Random intervals and a matching count of correct symbols.\\
Typical widths and volume & Sections~\ref{Cut-boxes:sec:typical} and~\ref{Cut-boxes:sec:volume}. The two powers of $k$ differ by $1/2$.\\
Cardinality averages & Proposition~\ref{Cut-boxes:prop:budget}. A necessary and sufficient weighted sum of widths.\\
Correlated spoke weights & Theorem~\ref{Cut-boxes:th:limit}. Both box bounds are sharp for chambers under a local integral condition.\\
\bottomrule
\end{tabularx}
\end{center}

\section{One hidden edge group per coordinate}\label{Cut-boxes:sec:chamber}\label{argument:Cut-boxes:th:vol}
A star with positive spokes $b_i$ places its centre according to the sign of $\langle b,y\rangle$ for terminal signs $y$. Two stars in adjacent chambers disagree on just one complementary pair. Joining their centres makes that pair sensitive to the new edge. The difficulty is to pay for all such edges while retaining the minimizing assignments.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,every node/.style={font=\small}]
\fill[MidnightBlue!7] (0,0)--(4,0)--(2,1.5)--cycle;
\fill[BrickRed!8] (4,0)--(4,3)--(2,1.5)--cycle;
\draw[gray] (0,0) rectangle (4,3);
\draw[gray,thick] (0,0)--(4,3);
\draw[MidnightBlue,thick] (0,3)--(4,0);
\draw[BrickRed,very thick] (2,1.5)--(4,0);
\draw[->,line width=.9pt] (2.23,.45)--(3.25,1.42);
\fill (2.23,.45) circle (2pt) (3.25,1.42) circle (2pt);
\node at (1.83,.39) {$C_-$};
\node at (3.62,1.5) {$C_+$};
\node[BrickRed] at (3.23,.88) {$F$};
\node at (1,2.68) {$\phi_x=0$};
\draw[gray!55] (4.75,-.1)--(4.75,3.1);
\node[anchor=west] at (5.25,2.73) {Edge joining the two chamber vertices};
\draw[thick] (6.0,1.84)--node[above]{$(k-\theta_F)a_F$}(11.2,1.84);
\fill (6,1.84) circle (2pt) (11.2,1.84) circle (2pt);
\node[below] at (6,1.84) {$C_-$};
\node[below] at (11.2,1.84) {$C_+$};
\node[align=left,anchor=west] at (5.25,.57) {$y=\pm x$\quad opposite signs, saving $\theta_Fa_F$\\[4pt]
$y\ne\pm x$\quad equal signs, no contribution};
\end{tikzpicture}
\caption{A two-dimensional section of the arrangement. Only the normal $x$ to the common facet gives a sign change across it. The scalar product gap $k-|\langle x,y\rangle|\ge2$ pays for every competing jump.}\label{Cut-boxes:fig:facet}
\end{figure}

Fix a pivot $p$. In $0<g_i<1$, $0<t<k$ put $b=g+t e_p$. For each nonconstant complementary pair choose one sign vector $x$ and cut the box by the plane $\phi_x=\langle b,x\rangle=0$. These planes are distinct. Make a vertex per full-dimensional chamber and join two for each common interior facet $F$. Take a nonnegative Lipschitz function $\psi$ vanishing on every lower face $g_i=0$ and an integrable $P\ge0$ satisfying
\[
       P b_i\ge \partial_{g_i}\psi\quad\text{a.e.},\qquad
       a_F=\frac1{\sqrt{k+1}}\int_F\psi\dd\sigma .
\]
Give the facet edge capacity $(k-\theta_F)a_F$ with $0\le\theta_F\le2$. Join terminal $i$ to chamber $C$ with capacity
\[
       \int_C(Pb_i-\partial_{g_i}\psi)\dd g\dd t+
               \int_{\partial C\cap\{g_i=1\}}\psi\dd\sigma .
\]
These weights are nonnegative and sum at $i$ to $\int P b_i$. Integrals without domains use the whole parameter box.

\begin{lemma}\label{Cut-boxes:lem:chamber}
For terminal signs $y$ the choice $s=\operatorname{sign}\phi_y$ of chamber signs minimizes throughout, and
\begin{equation}\label{Cut-boxes:eq:chamber}
 h(y)=\frac12\int P\left(\sum_i b_i-|\phi_y|\right)
                     -\sum_{F\subseteq\{\phi_y=0\}}\theta_Fa_F .
\end{equation}
\end{lemma}
\begin{proof}\label{argument:Cut-boxes:lem:chamber}
For arbitrary chamber signs $s$ write $\Delta_F s$ for the jump towards increasing $\phi_x$, where $x$ defines $F$. Integrating by parts chamber by chamber, the sum of the terminal edge capacities times their endpoint sign products equals
\[
                  \int P\phi_y s+\sum_F a_F\langle x,y\rangle\Delta_F s .
\]
The $g$ part of the unit normal is $x/\sqrt{k+1}$. Upper boundary terms cancel, lower terms vanish, and $t$ faces have zero $g$-normal. The terminal cost is half the total terminal weight minus half this expression. Add the hidden cost $\frac12\sum_F(k-\theta_F)a_F|\Delta_F s|$. The integral is at most $\int P|\phi_y|$. When $x\ne\pm y$ the hidden cost covers the jump term by the scalar product gap in Figure~\ref{Cut-boxes:fig:facet}. On its own facets the designated pair can save at most $\theta_Fa_F$ each. The stated signs attain every bound at once.
\end{proof}

\section{Spoke densities and independent widths}\label{Cut-boxes:sec:density}
Use one copy for each pivot, sharing just the terminals. Put
\[
 S=\sum_i g_i,\quad m_0=\min_i g_i,\quad d=\lceil\log(2k)\rceil+4,\quad
 f(g)=\prod_{i=1}^k d g_i^{d-1}.
\]
For the full cube take
\[
            \psi(g,t)=\frac{f(g)}{1+|t-S|},\qquad P=d\psi/m_0^2 .
\]
The derivative bound follows from $\partial_{g_i}\psi\le d\psi/g_i$. Under $f$, $\Pr(m_0<z)\le k z^d$. Integrating the bound $\min(1,ku^{-d/2})$ for $\Pr(m_0^{-2}>u)$ above one with the split at $k^{2/d}$ gives $\EE m_0^{-2}=O(1)$. The $t$ integral of $(1+|t-S|)^{-1}$ is at most $2\log(1+k)$. Hence the total terminal weight over all copies is $O(k^2\log^2(2k))$.

For fixed $y$ let $s_+,s_-$ be the two sums of spokes $g_i$ by sign. Almost surely they differ. Each pivot on the smaller side gives one tie at $t=|s_+-s_-|$. The area element of this graph is $\sqrt{k+1}\dd g$, cancelling the normal factor. Other planes meet it in surface measure zero. If the smaller side contains $r$ sites, its weight is at most $r$. Summing over pivots therefore gives facet mass at least
\[
             \int\frac{r f(g)}{1+2\min(s_+,s_-)}\dd g\ge\frac13 .
\]
Varying $\theta_F$ from zero to at most one gives a common width $1/3$ before normalization, independently at each mask. Each edge retains at least $(k-1)/k$ of its upper weight. The top corner is symmetric by summation over pivots. There are at most $\sum_{i=0}^{k+1}\binom Ni$ chambers per copy, by adding planes one at a time and counting the chambers on the new plane. This proves the cube construction.

\subsection{Integer capacities}\label{Cut-boxes:sec:integer}
One can realize every lattice point of a cube with side at least $cD/(k^2\log^2(2k))$ before normalization with an integer divisor $D$ of $O(k^2)$ bits. Let $E,J$ count the possible edges and chambers. For each chamber choose an integer spoke vector $w$ with entries at most $W=k^k$ and signed margins at least one for every terminal pattern in its prescribed direction. Indeed rescale an interior point to make these inequalities feasible over nonnegative reals. Take a vertex of this pointed polyhedron and clear its determinant. Cramer's rule and the determinant bound for matrices with entries of modulus at most one suffice.

Multiply weights by $B=2^{k^2}(1+E+kJ(2E+1)W)$. Round terminal incidences up and allow integers from $\lceil B(k-1)a_F\rceil$ to $\lceil Bka_F\rceil$ on each facet edge. Any such graph differs from a scaled allowed graph by at most one per edge. The chosen shore can therefore lose at most $2E$ against a competitor. Add $(2E+1)w_i$ to each corresponding terminal incidence at each chamber. Every flipped chamber then costs at least $2E+1$ extra, making the chosen assignment unique. Each coordinate retains at least $B/3-E\ge B/4$ unit decreases for large $k$. The summed terminal weight is $O(Bk^2\log^2(2k))$. Sum over terminal permutations for a symmetric top and take $D$ to be the resulting total terminal weight. Integer intervals add without gaps and $\log D=O(k^2)$.

\subsection{A wider box on most coordinates}\label{Cut-boxes:sec:typical}
Instead use $\psi=f\exp(-t/\sqrt k)$ and the same rule for $P$. The total terminal weight is $O(k^{5/2}\log(2k))$. For $a=|\sum y_i|$ the signed sum of the $g_i$ has absolute mean at most $a$ and variance at most $k$. With probability at least $3/4$ its magnitude is at most $a+2\sqrt k$. There are at least $(k-a)/2$ pivots on the side of smaller weight. The same area computation gives normalized widths
\begin{equation}\label{Cut-boxes:eq:wide}
            w_y\ge\frac{c(1-a/k)e^{-a/\sqrt k}}{k^{3/2}\log(2k)} .
\end{equation}
For uniform nonconstant signs the means of $a/\sqrt k$ and $-\log(1-a/k)$ are bounded. Use the second moment for the first, and split at $k/2$ for the second, using the exponential binomial tail and the bound $\log k$ above the split. The geometric mean of the widths proves the lower bound for $V_k$.

\section{The budget across cut sizes}\label{Cut-boxes:sec:budget}
For a table write $\bar h_s$ for its average on sets of size $s$. Put $m=\lfloor k/2\rfloor$ and $a=k-m$. Complementary sizes have equal averages.

\begin{proposition}\label{Cut-boxes:prop:budget}
For $m\ge3$, the image of $\HH_k$ under cardinality averaging contains a box of full widths $w_s\ge0$, $1\le s\le m$, if and only if, with $e_s=w_s/(2s)$,
\begin{equation}\label{Cut-boxes:eq:budget}
              2e_1+4\sum_{s=2}^{m-1}e_s+(2+2/a)e_m\le\frac1{ma}.
\end{equation}
Every box of individual cut values must satisfy this inequality for its mean widths at each size.
\end{proposition}
\begin{proof}\label{argument:Cut-boxes:prop:budget}
The average entropy inequalities of Czech, Shuai, Wang and Zhang \cite[eq.~(17)]{CSWZ} give
\[
          2\bar h_s/s\ge \bar h_{s-1}/(s-1)+\bar h_{s+1}/(s+1),
                       \qquad 2\le s\le m .
\]
One can lift from $2s$ terminals by grouping all extra terminals with one distinguished terminal and averaging the choices. The new middle average is $\bar h_s$ by complementation. The average at $s-1$ becomes $((s+1)\bar h_{s-1}+(s-1)\bar h_{s+1})/(2s)$, giving the formula. Subadditivity also gives $\bar h_1\ge\bar h_2/2$.

Write $b_s$ for the centre of the desired interval, $u_s=b_s/s$ and $d_s=u_{s-1}-u_s$ for $s\ge2$. Taking worst endpoints in each inequality gives
\begin{align*}
 d_2&\ge e_1+e_2,\\
 d_{s+1}-d_s&\ge e_{s-1}+2e_s+e_{s+1}\qquad(2\le s<m),\\
 d_m+e_{m-1}+(1+1/a)e_m&\le u_m/a .
\end{align*}
For $k=2m$ the last comparison is
$(1-1/m^2)(b_m-w_m/2)\ge b_{m-1}+w_{m-1}/2$. Dividing by $m-1$ gives the multiplier $(m+1)/m$ on the lower endpoint of $u_m$. For $k=2m+1$, $\bar h_{m+1}=\bar h_m$. Summation using $u_m\le1/m-e_m$ gives \eqref{Cut-boxes:eq:budget}.

Conversely choose $u_m=1/m-e_m$, take the lower bounds on successive differences with equality and solve backwards. The budget gives the last comparison. For any choice of endpoints or intermediate values, now write $u_s$ for the chosen values divided by $s$ and $d_s$ for their successive decreases. Then
\[
                  0\le d_2\le\cdots\le d_m\le u_m/a .
\]
In particular $u_m\ge0$, and $s u_s$ is nondecreasing up to $m$ since $u_s-(s-1)d_s\ge0$. Thus all entries are in $[0,1]$.

To see sufficiency directly, the nonnegative quantities $d_2$, $d_{s+1}-d_s$ and $u_m/a-d_m$ are linear coordinates on the resulting cone. Its rays are proportional to
\[
                         u_s=2(k-\max\{s,j\})/k,\quad 1\le j\le m .
\]
These are averages of stars with one distinguished spoke of weight $k-2j+1$ and all others of weight one. When the distinguished terminal lies in the $s$-set the cost is $\min(k-2j+s,k-s)$, and otherwise it is $s$. Averaging over the distinguished terminal gives the displayed formula. Nonnegative combinations of these averaged stars realize the chosen vector with its prescribed maximum.

Finally, the image of a box of individual values contains the box of average intervals by varying each cardinality separately. Complementary pairs at even middle size are counted twice with equal weights. This proves the necessity assertion.
\end{proof}
Substituting $w_s=L_k$ gives $2L_k\log m+O(L_k)$ on the left of \eqref{Cut-boxes:eq:budget}. This proves the upper bound on $L_k$.

\section{Curvature and volume}\label{Cut-boxes:sec:volume}
For a submodular function $f$ on $l$ bits with values in $[0,1]$ set
\[
 \Delta_{ij}f(A)=f(A+i)+f(A+j)-f(A)-f(A+i+j)\ge0,
\]
where $i,j$ are distinct and outside $A$. Choose an unordered pair uniformly and then choose $A$ uniformly from the other bits.

\begin{lemma}\label{Cut-boxes:lem:curvature}
The mean of $\Delta_{ij}f(A)$ is $O(l^{-3/2})$. For each set $S$ of size at least two take the first two elements $i,j$ in a uniform random order of the ground set and select the difference at $A=S\setminus\{i,j\}$. The expected sum of the selected differences is $O(2^l l^{-3/2})$.
\end{lemma}
\begin{proof}\label{argument:Cut-boxes:lem:curvature}
The cardinality means form a concave sequence by submodularity. In the interval from $l/5$ to $4l/5$ the slopes are $O(1/l)$ in absolute value by the secants to the endpoints. The nonnegative downward changes of slope sum there to $O(1/l)$. Each size has binomial probability $O(l^{-1/2})$, and the tails have exponentially small total mass. This proves the first assertion. The order selects a uniform pair within each $S$. In the central interval the ratio $\binom ls/\binom{l-2}{s-2}$ is bounded. The same tail estimate proves the second assertion.
\end{proof}

Cut minimization gives submodularity by taking intersections and unions of minimizing shores. Omit the purifier and take $l=k-1$. Retain singleton entries and replace each other entry by its selected difference. This linear transformation is triangular with determinant of modulus one. Average over orders and also over $\HH_k$ with normalized Lebesgue measure, then fix an order attaining the expected sum bound. At least half the volume maps into the product of the unit singleton box and a nonnegative simplex with coordinate sum at most $CN k^{-3/2}$ in dimension $N-l$. Hence
\[
              \operatorname{vol}_N(\HH_k)\le
                    2\frac{(CN k^{-3/2})^{N-l}}{(N-l)!}.
\]
Taking roots proves the remaining assertion of Theorem~\ref{Cut-boxes:th:vol}.

\section{The cost of one query}\label{Cut-boxes:sec:cost}\label{argument:Cut-boxes:th:sketch}
On an $l$-bit subcube round to multiples of $u$. Store the empty and singleton values, then each selected difference, all in grid units. These integers recover the rounded values in increasing order of cardinality. By Lemma~\ref{Cut-boxes:lem:curvature} a suitable order gives total absolute magnitude at most
\begin{equation}\label{Cut-boxes:eq:desc}
              C2^l(1+l^{-3/2}/u)\qquad(l\ge2,\ 0<u\le1).
\end{equation}
Indeed each difference changes by at most two units and the $l+1$ initial values contribute at most $(l+1)(1+1/u)$. A list of $t$ integers of total absolute value at most $B$ costs at most $t\log_2(1+B/t)+O(t)$ bits by signs and stars and bars.

\subsection{A random interval of coordinates}
Number the nonempty masks avoiding the purifier by $1,\ldots,N$ in binary order. Choose a uniform cyclic interval of length $t=\lceil\rho N\rceil$. Send its starting point. Each query is included with probability $t/N$. Split at the wrap and write each piece as a disjoint union of maximal binary intervals, where a binary interval fixes a prefix and leaves the other bits free. There are at most four of each size since the parent must cross an endpoint.

On intervals with at least $k/2$ free bits use \eqref{Cut-boxes:eq:desc} at $u=\epsilon$. The others have $O(2^{k/2})$ coordinates in total and can be stored as raw rounded integers. Thus exactly $t$ integers, with total magnitude at most $C_\rho t(1+2^J)$, suffice. The orders and starting point cost $O(k^2\log(2k))$ further bits. This proves the upper bound $tJ+O_\rho(N)$ at high precision. If $\rho=1$ use the full interval deterministically.

\subsection{Counting correct symbols}
In each interval of \eqref{Cut-boxes:eq:wide} put symbols $4\epsilon$ apart, using at least one. Their alphabet sizes $Q_i$ satisfy
\[
 \log_2 Q_i\ge J-\log_2\log(2k)-u_i,\qquad u_i\ge0,\quad\sum_i u_i=O(N)
\]
by the imbalance estimates following \eqref{Cut-boxes:eq:wide}. Take a uniform word of independent symbols. Sample one encoding tape and a decoding tape for every query, retaining shared public coins. If $Z$ is the number correctly decoded after rounding to the nearest symbol, then $\EE Z\ge \rho N$, so
\[
               \Pr(Z\ge t)\ge\frac{\rho N-t+1}{N-t+1}.
\]
Write $\rho=a/b$ in lowest terms. Since $t=\lceil aN/b\rceil$, the numerator is a positive multiple of $1/b$. Freeze tapes succeeding on at least $c_\rho/N$ of the words. A message and a set $S$ of $t$ correct answers fix all symbols in $S$. Thus
\[
 \frac{c_\rho}{N}\le
 2^{R_{\epsilon,\rho}+1}\sum_{|S|=t}\prod_{i\in S} Q_i^{-1}
 \le 2^{R_{\epsilon,\rho}-tJ+t\log_2\log(2k)+O(N)}.
\]
This keeps the ceiling in $t$ even when $J\gg N$. For fixed $\alpha$, monotonicity and rational approximation give the leading term for every real $\rho$.

\subsection{Above the transition}
Suppose $\epsilon k^{3/2}\to\infty$, capping $\epsilon$ at $1/2$. Fix $b\ge2$. Choose an ordered sample of $b$ distinct uniform nonpurifier bits and a random base assignment on them. Regard the base and its $b$ neighbours as $b+1$ functions on the remaining $l=k-1-b$ bits. Use \eqref{Cut-boxes:eq:desc} with $u=\epsilon/(8b)$. For fixed $b$ and sufficiently large $k$ this costs $O((b+1)2^l)$ bits with an absolute constant.

On each $b$-cube predict by the affine function matching the base and its neighbours. The rounded data change this prediction by at most $\epsilon/4$. With unrounded data the error telescopes into at most $\binom b2$ signed mixed differences, by returning the preceding bits in each increment to the base one at a time. Averaging uniformly over the vertices and random choices, each used pair is uniform and the other bits are uniform conditional on the two changes. Lemma~\ref{Cut-boxes:lem:curvature} bounds each expected absolute contribution by $O(k^{-3/2})$. Send the unrounded prediction errors rounded to multiples of $\epsilon$. Their expected total integer magnitude is $O(b^2 N/(\epsilon k^{3/2}))=o(N)$ since rounding to the nearest integer has magnitude at most twice the initial magnitude. Fix choices attaining this bound. A list of length $N+1$ with magnitude sum $o(N)$ costs $o(N)$ bits by stars and bars with signs only at nonzero positions. The final error is at most $3\epsilon/4$. The limiting upper bit rate per coordinate is at most $C(b+1)/2^b$. Letting $b$ grow proves Theorem~\ref{Cut-boxes:th:sketch}.

\begin{research}\label{question-1}
At the transition $\epsilon=c k^{-3/2}$ with fixed $c>0$ and success probability $\rho>1/2$, does $R_{\epsilon,\rho}/N$ have a limit? Is it positive for any $c$? The bounds above leave a logarithmic uncertainty in the location of this transition.
\end{research}

\section{How much can the spoke density improve the boxes?}\label{Cut-boxes:sec:obstruction}

The minimum spoke costs a logarithm in the two constructions. To test whether correlations can remove this loss, allow any finite sum of the graphs of Section~\ref{Cut-boxes:sec:chamber}, with different pivots, $\psi$ and $P$ in each copy. Vary only the independent facet parameters in $[0,2]$, with one common normalization. Put
\[
      \psi^*(g,t)=\sup_{\substack{0\le v\le k\\ |v-t|\le1}}\psi(g,v).
\]
\begin{theorem}\label{Cut-boxes:th:limit}
Suppose that in each copy, for almost every $g$,
\[
                     \int_0^k\psi^*(g,t)\dd t\le A\int_0^k\psi(g,t)\dd t .
\]
If any member of the family has maximum at most one, let $w_s$ be the mean available width at size $s$ and $w$ the arithmetic mean on nonconstant complementary pairs. For $K=\lfloor\sqrt k\rfloor$ and sufficiently large $k$,
\[
        \sum_{s=1}^K\frac{w_s}{s}\le\frac{CA}{k^2\log k},
        \qquad w\le\frac{CA}{k^{3/2}\log k}.
\]
\end{theorem}
For bounded $A$ the two constructions have the optimal orders in this family for the full side and the geometric mean of rectangular widths. Both densities have $A\le3$ by pointwise comparison. The second conclusion concerns individual boxes. A union or a convex hull can have larger volume.

\begin{proof}\label{argument:Cut-boxes:th:limit}
Consider one copy. Put $n=k-2$ and partition according to the largest $g_j$ among nonpivot indices. With $j,g_j,g_p,t$ fixed, the remaining variables range over $(0,g_j)^n$. Denote their indices by $I$ and their sum by $W$. On this box we claim
\begin{equation}\label{Cut-boxes:eq:soft}
                    \int\frac nW\psi\le\frac4{n\log n}\int WP .
\end{equation}
Take $\lambda=n\log n/(2(W+\eta))$ for $\eta>0$, and
\[
             u_i=\frac{\exp(-\lambda g_i)}{\sum_{j\in I}\exp(-\lambda g_j)} .
\]
Jensen gives denominator at least $\sqrt n$, so $\max u_i\le n^{-1/2}$. The weights decrease with $g_i$, whence $\sum u_i g_i\le W/n$. The derivative of $\lambda$ contributes zero to the divergence since its partial derivatives coincide and $\sum_i u_i=1$. Thus
\[
              -\sum_{i\in I}\partial_i u_i
                 =\lambda\left(1-\sum_{i\in I}u_i^2\right)\ge\lambda/2 .
\]
Integrate against $\psi$ by parts. The lower faces contribute zero and the upper faces have the favourable sign. The resulting integral is at most $\int\sum u_i\partial_i\psi\le\int WP/n$. Let $\eta$ decrease to zero. This proves \eqref{Cut-boxes:eq:soft} without an assumption on the variation in $t$.

For independent uniform signs, the expected absolute signed sum of the $b_i$ is at most $\sqrt{b_* T}$ by the second moment, with $T=\sum b_i$ and $b_*=\max b_i$. Therefore $(T-\sqrt{b_* T})/2\ge(T-b_*)/4\ge W/4$. Every allowed member retains at least $1-2/k$ of the upper edge weights. Averaging the top corner in \eqref{Cut-boxes:eq:chamber} shows that the sum over copies of the integrals of $WP$ is bounded by $4/(1-2/k)$, absorbing the normalization into the densities.

For fixed signs let $v$ be the unique real tie in the pivot parameter. Only $0\le v\le k$ can contribute, with width at most twice the integral over $g$ of $\psi(g,v)$. For such a tie,
\[
              \psi(g,v)\le\int_{[0,k]\cap[v-1,v+1]}\psi^*(g,t)\dd t .
\]
Take negative signs on a uniform $s$-subset $U$. For fixed $g,t$ we show that
\begin{equation}\label{Cut-boxes:eq:visit}
           \sum_{s=1}^K\frac{k}{s}\Pr_{|U|=s}
                    (0\le v\le k,\ |v-t|\le1)\le Cn/W .
\end{equation}
If $p\notin U$ a nonnegative tie requires at least half the total $g$-weight in $U$, an event of probability at most $2s/k$ by Markov. Also $\Pr(p\in U)=s/k$. The sum is thus at most $3K$, sufficient when $W\le4K$ since $K^2\le k$. When $W>4K$ the first case is impossible. Conditional on $p\in U$, take the other $s-1$ elements as the first positions of a uniform random order of the other indices. The tie equals the total $g$-weight minus twice that of $U$. Hence the event places the running sum in one fixed interval of length one. At each of the first $K$ positions the conditional expectation of the next weight is at least $(W-K)/(k-1)$. The sum of next weights taken while the running sum lies in that interval is at most two by monotonicity and the final overshoot. Taking expectations gives \eqref{Cut-boxes:eq:visit}. Integrate against $2\psi^*$, apply the hypothesis and \eqref{Cut-boxes:eq:soft}, sum over copies and divide by $k$.

For the mean width take independent uniform signs. A tie within distance one of $t$ requires $|\sum_i b_i y_i|\le1$. On $[-1,1]$ the function $(\sin(x/2)/(x/2))^2$ is bounded below by a positive constant. It equals $\int_{-1}^1 e^{iux}(1-|u|)\dd u$ by integration. Taking expectations and dropping two factors of modulus at most one bounds the probability by
\[
 C\int_{-1}^1\prod_{i\in I}|\cos(u g_i)|\dd u
 \le C\int_{-1}^1\exp\Big(-\frac{u^2}2\sum_{i\in I}g_i^2\Big)\dd u
 \le C\sqrt n/W .
\]
Excluding constant signs costs a bounded factor. Integrating against $2\psi^*$ as above proves the second assertion.
\end{proof}

\begin{corollary}\label{Cut-boxes:ball}
There is a permutation-invariant table $h_0\in\HH_k$ such that every valid homogeneous cut inequality $u\cdot h\ge0$ satisfies
\[
                     u\cdot h_0\ge\frac{c\|u\|_1}{k^2\log^2(2k)}.
\]
Every signed table of maximum norm one is a difference of two elements of $\HH_k$ times a factor at most $Ck^2\log^2(2k)$. 
\end{corollary}
\begin{proof}\phantomsection\label{Cut-boxes:pf:ball}
Center the common cube in Theorem~\ref{Cut-boxes:th:vol} at $h_0$, and evaluate at the corner opposite the signs of $u$. For the difference use two points displaced in opposite directions by half the side times the signed table.
\end{proof}
\subsection{An extremal signed table}

Let $\Lambda_k$ be the least $\lambda$ such that every signed table $z$ on complementary pairs with $\|z\|_\infty\le1$ can be written $\lambda(h^+-h^-)$ with $h^\pm\in\HH_k$. The two networks may depend arbitrarily on $z$. Write $\Lambda_k^{\rm sym}$ for the same constant on signed tables depending only on the size of the smaller side.

\begin{theorem}\label{Cut-boxes:difference}
For $m=\lfloor k/2\rfloor\ge3$ and $a=k-m$,
\[
 \Lambda_k^{\rm sym}=ma\left(1+2\sum_{s=2}^{m-1}\frac1s+\frac{1+1/a}{m}\right)
              \le \Lambda_k\le C k^2\log^2(2k).
\]
The first quantity is the reciprocal of the largest common side after cardinality averaging. The signed table $z_s=(-1)^s$ attains it even when the two networks need have no symmetry. In particular $\Lambda_k\ge(1/2+o(1))k^2\log k$.
\end{theorem}
\begin{proof}\phantomsection\label{Cut-boxes:pf:difference}
Averaging over terminal permutations preserves the section. Hence for symmetric targets one can insist on symmetric networks in the sense of invariant tables. Use the linear transformation $T$ of Proposition~\ref{Cut-boxes:prop:budget}, defined for signed inputs by
\[
 u_s=z_s/s,\quad d_s=u_{s-1}-u_s,\qquad
 Tz=(d_2,d_3-d_2,\ldots,d_m-d_{m-1},u_m/a-d_m).
\]
It is invertible by backward substitution. The image of the symmetric section is exactly $y\ge0$, $\sum y_j\le1/(ma)$, by the star construction and $\sum (Tz)_j=z_m/(ma)$. The least scale for one $z$ is thus
\[
        ma\max\{\|(Tz)_+\|_1,\|(Tz)_-\|_1\}
            =\frac{ma}{2}\left(\|Tz\|_1+\frac{|z_m|}{ma}\right).
\]
The alternating table makes every term of every row agree in sign and has $|z_m|=1$. Summation of the absolute row coefficients gives
$2+4\sum_{s=2}^{m-1}1/s+(2+1/a)/m$.
This proves the formula and comparison with~\eqref{Cut-boxes:eq:budget}. The upper bound follows from the common cube of Theorem~\ref{Cut-boxes:th:vol} by taking two opposite displacements about its center.
\end{proof}

\begin{research}\label{question-2}
Is the upper bound $V_k=O(k^{-3/2})$ sharp up to constants, or must every full-dimensional subset of the normalized cone pay a logarithmic loss in volume radius?
\end{research}

\clearpage
\endgroup
\begingroup
\def\theHsection{III.\arabic{section}}
\def\theHmaintheorem{III.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{III.\arabic{figure}}
\def\theHtable{III.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{III.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{III. Independent terminal cuts of a prescribed size}{chapterIII}
\phantomsection\label{part-Cut-layers}
\markboth{Eren Ercan}{Part III}
\begin{center}
{\scshape Part III}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Independent terminal cuts of a prescribed size\end{minipage}
\end{center}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}

\section{One layer of the entropy cone}

An undirected graph with nonnegative capacities and $k$ labelled terminals gives a table $h(S)$, the minimum capacity of a shore containing precisely the terminals in $S$. We count $S$ and $S^c$ once, take $s=\min(|S|,k-|S|)$ as the size and require $\max h\le1$. This is the normalized graph model of the holographic entropy cone, with the purifier among the terminals \cite{avis}.

\begin{maintheorem}\label{Cut-layers:th:layer}
Let $1\le s\le k/2$ and set
\[
 p_s=\frac12\,4^{1-s}\binom{2s-2}{s-1},\qquad
 w_{k,s}=\frac{p_s}{k-s}
 \begin{cases}s/k,&2s<k,\\1,&2s=k.\end{cases}
\]
There is a symmetric upper corner in the normalized cone from which each cut of size $s$ can be decreased independently by any amount in $[0,w_{k,s}]$, with all other entries fixed. A single graph of order $2^{O(k^2)}$ suffices. Its terminal incidences and a choice of minimizing shores stay fixed. The capacities can be rational at every rational choice of decreases. For $s\ge2$ each varying edge keeps at least $(s-1)/s$ of its upper weight.
\end{maintheorem}

Here $p_s\sim 1/(2\sqrt{\pi s})$. At $k=2s$ the side is asymptotic to $\sqrt{2/\pi}\, k^{-3/2}$. At fixed $s$ the order $k^{-2}$ agrees with the upper bound from the cardinality averages of \cite{CSWZ} and \hyperref[part-Cut-boxes]{Part~II}. The comparison for growing $s$ is given in Section~\ref{Cut-layers:sec:sharp}.

\begin{maintheorem}\label{Cut-layers:th:score}
For a family $\mathcal X$ of balanced signs in $\{-1,1\}^k$, with one orientation per cut, put
\[
 d_x=\operatorname{dist}_2\big(x,\conv(\{0\}\cup\{\pm y:y\in\mathcal X,\ y\ne x\})\big).
\]
The projection to $\mathcal X$ contains a box of widths at least $c\,d_x/k$. If the signs are separated up to reversal by at least $\alpha k$ Hamming steps, the widths are at least $c\alpha/\sqrt k$.
\end{maintheorem}
Here and below $\conv$ denotes the convex hull. This second assertion concerns projected coordinates. Theorem~\ref{Cut-layers:th:layer} fixes everything outside the layer.

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.3\linewidth}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\
\midrule
A single size & Theorem~\ref{Cut-layers:th:layer}, Section~\ref{Cut-layers:sec:proof}. Deleting one component of a vector field fixes every unselected coordinate.\\
Balanced families & Theorem~\ref{Cut-layers:th:score}, Section~\ref{Cut-layers:sec:gap}. A Euclidean distance gives the gap between two possible jumps.\\
Optimality for the method & Theorem~\ref{Cut-layers:th:upper}, Section~\ref{Cut-layers:sec:sharp}. A swap of two terminals bounds the mean width.\\
Fixed error & Proposition~\ref{Cut-layers:prop:pack}. A Hilbert space packing bound is attained in order by binary codes.\\
\bottomrule
\end{tabularx}
\end{center}

\section{A signed parameter for each terminal}\label{Cut-layers:sec:proof}\label{argument:Cut-layers:th:layer}

Fix a terminal $p$. Represent every cut by the shore containing $p$, with signs $y_i=1$ there and $-1$ elsewhere. We first vary just the shores $S$ of cardinality $s$ containing $p$. Set
\[
 w_i=1\quad(i\ne p),\qquad w_p=k-2s+1,\qquad
                  w\cdot y=2(|\{i:y_i=1\}|-s).
\]
The last formula uses $y_p=1$. Take the product density $f(t)=2^{-k}\exp(-\sum |t_i|)$ on $\R^k$. For each target $S$ cut the space by the hyperplane $\sum_{i\in S}t_i=0$. Make one hidden vertex per chamber $C$. Its edge to terminal $i$ has capacity
\begin{equation}\label{Cut-layers:eq:terminal}
                 \int_C (w_i+\operatorname{sgn}t_i) f(t)\,dt .
\end{equation}
These capacities are nonnegative and total $w_i$ at that terminal. For a common facet $F$ on the plane of $S$, join the two hidden vertices by an edge of weight
\[
               (s-\theta_S)a_F,\qquad
               a_F=\frac1{\sqrt s}\int_F f\,d\sigma,\qquad 0\le\theta_S\le1.
\]
The corresponding construction for simultaneous boxes in \hyperref[part-Cut-boxes]{Part~II} uses positive spoke parameters. The signed parameters here use the fact that every chosen terminal configuration annihilates $w$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex,x=1cm,y=1cm]
\draw[gray] (0,0) rectangle (4,3.2);
\fill[MidnightBlue!7] (0,3.2)--(2,1.6)--(0,0)--cycle;
\fill[BrickRed!7] (4,3.2)--(2,1.6)--(4,0)--cycle;
\draw[gray,thick] (0,0)--(4,3.2) (0,3.2)--(4,0);
\draw[MidnightBlue,very thick] (2,1.6)--(4,3.2);
\draw[->,thick] (2.4,2.86)--(3.14,1.94);
\node at (1.04,1.62) {$-$};
\node at (3.38,1.53) {$+$};
\node[MidnightBlue,fill=white,inner sep=1.2pt] at (1.31,2.78) {$\sum_{i\in S}t_i=0$};
\draw[gray!60] (4.48,0)--(4.48,3.2);
\node[anchor=west] at (4.82,2.96) {Flux across a facet of $S$ in units of $a_F$};
\foreach \h/\a/\b in {2.16/{Y=S}/{s},1.32/{|Y|=s,\ Y\ne S}/{\le s-2},0.48/{|Y|\ne s}/{\le s-1}}{
\node[anchor=west] at (4.82,\h) {$\a$};
\node[anchor=west] at (12.32,\h) {$\b$};}
\foreach \i in {0,...,3}{
\node[MidnightBlue] at (8.66+.86*\i,2.16) {$+1$};
\node at (8.66+.86*\i,1.32) {$+1$};
\node at (8.66+.86*\i,.48) {$\pm1$};}
\fill[white] (9.99,1.06) rectangle (10.77,1.57);
\node[BrickRed] at (10.38,1.32) {$-1$};
\fill[white] (8.17,.21) rectangle (9.12,.75);
\node[BrickRed] at (8.66,.48) {$0$};
\node[below] at (8.66,.13) {$p$};
\end{tikzpicture}
\caption{Four entries of a facet normal are illustrated. The last column bounds the absolute sum over all $s$ entries. In the middle row a disagreement occurs and the pivot still agrees. In the bottom row the pivot is removed, since the nonzero imbalance pays for its deletion.}\label{Cut-layers:fig:facet}
\end{figure}

\subsection{The minimizing assignments}
Write $Y=\{i:y_i=1\}$. Let $u_C=\pm1$ be any chamber signs and $\Delta_F u$ the jump toward increasing $\sum_{i\in S}t_i$. For each constant vector $v$, integration by parts gives
\begin{equation}\label{Cut-layers:eq:flux}
 \sum_C u_C\int_C (w+\operatorname{sgn}t)\cdot y\, f
 =
 \int u\big(w\cdot y+(\operatorname{sgn}t)\cdot(y-v)\big) f
 +\sum_{S,F}a_F\Big(\sum_{i\in S}v_i\Big)\Delta_F u.
\end{equation}
Indeed $\partial_i f=-f\operatorname{sgn}t_i$ almost everywhere. Truncation at a large box gives vanishing exterior terms by exponential decay. The terminal cost is $k-s$ minus half the left side, and the hidden cost is half the sum of $(s-\theta_S)a_F|\Delta_Fu|$.

When $|Y|=s$, use $v=y$. The integral vanishes. For $S\ne Y$, the pivot belongs to both shores and some member of $S$ is outside $Y$, so $|\sum_{i\in S}v_i|\le s-2$. On its own facets $Y$ can save at most $\theta_Ya_F$ each. The sign of $\sum_{i\in Y}t_i$ realizes just those jumps and in the correct direction. This gives cost
\[
                       k-s-\theta_Y\sum_{F\text{ on }Y}a_F.
\]
When $|Y|\ne s$, use $v=y-e_p$. Each jump coefficient has absolute value at most $s-1$. The residual integrand has sign fixed by $w\cdot y$, since its magnitude before the perturbation is at least two. A constant chamber sign is optimal, so the cost stays $k-s-|w\cdot y|/2$.

\subsection{The section integral}
The total mass on the plane of $Y$ is the density at zero of the sum of $s$ independent Laplace variables. Fourier inversion gives
\[
         \sum_{F\text{ on }Y}a_F
       = \frac1{2\pi}\int_{\R}(1+\xi^2)^{-s}\,d\xi=p_s.
\]
All planes are distinct, and their intersections have surface measure zero. At $\theta=0$ the table is the star with spokes $w$. Sum the $k$ graphs with common terminals and divide by $k(k-s)$. When $2s<k$ each cut of size $s$ is a target for $s$ pivots. At equality it is a target for every pivot. This proves the width formula and the symmetry assertion. The standard hyperplane count with at most $2^k$ planes in dimension $k$ gives $2^{O(k^2)}$ vertices. For rationality subdivide each chamber by orthants and triangulate the resulting pointed rational cones. In the orthant of sign $\sigma$, a full cone with rational generating columns $v_i$ has mass
\[
        2^{-k}|\det(v_1,\ldots,v_k)|\prod_i\langle\sigma,v_i\rangle^{-1},
\]
by integrating its nonnegative coefficients separately. For a facet project away the pivot, which has coefficient one in the equation of the plane. This changes $d\sigma_F/\sqrt s$ to Lebesgue measure in dimension $k-1$. The same calculation with the restricted linear exponent gives rational masses. Count a facet contained in a coordinate plane only once. Taking the same rational decrease parameter in each participating pivot realizes the required rational choices. This proves Theorem~\ref{Cut-layers:th:layer}.

\begin{corollary}\label{Cut-layers:cor:sketch}
For fixed success probability $\rho>0$ and $\epsilon k^{3/2}\to0$, the one-query message length for cuts of size $\lfloor k/2\rfloor$ is at least
\[
       \rho N_s\log_2\frac1{\epsilon k^{3/2}}-O_\rho(N_s),
       \qquad N_s=\binom{k}{s}/(1+\mathbf1_{2s=k}).
\]
At error $c k^{-3/2}$ for sufficiently small $c=c(\rho)$ the lower bound is $\Omega_\rho(2^k/\sqrt k)$. All other entries may be given free to the decoder.
\end{corollary}
\begin{proof}\label{argument:Cut-layers:cor:sketch}
Use $l\ge c_0/(\epsilon k^{3/2})$ equally spaced choices more than $2\epsilon$ apart in each interval. Take independent uniform choices. Include public randomness in the conditioning. For each symbol, the error indicator and the symbol on failure give conditional entropy at most $1+(1-\rho)\log_2 l$ given the message and randomness, by using a deterministic most likely decoder. Subadditivity gives the bound.
\end{proof}

\section{Euclidean separation}\label{Cut-layers:sec:gap}
Let $f$ now be a positive probability density, locally Lipschitz with exponential decay, with score $b=-\nabla\log f$ satisfying $|b_i|\le w_i$ almost everywhere. Take any family $\mathcal X$ of signs with $w\cdot x=0$ for every $x$. Use one nonzero normal $v_x$ per target and set
\[
 \lambda_x=\langle x,v_x\rangle-\max\big(\{0\}\cup
       \{|\langle y,v_x\rangle|:y\in\mathcal X,\ y\ne x\}\big)>0,\quad
 q_x=\frac1{\|v_x\|_2}\int_{v_x^\perp}f\,d\sigma .
\]
The chamber construction gives independent widths $\lambda_x q_x$ before normalization. Indeed use terminal capacities $\int_C(w_i+b_i) f$, and on the facets for $x$ use the section masses times $\langle x,v_x\rangle-\theta_x$ with $0\le\theta_x\le\lambda_x$. The normals define distinct hyperplanes by the strict margins. Apply \eqref{Cut-layers:eq:flux} with the test sign itself as the constant vector. All competing jumps are covered and the designated sign change realizes its full saving. The sum of all terminal incidences is $W=\sum_iw_i$. A constant choice of the hidden signs costs at most $W/2$ for any cut, so division by $W/2$ suffices.

\begin{proof}[Proof of Theorem~\ref{Cut-layers:th:score}]\label{argument:Cut-layers:th:score}
Use unit weights and the product Laplace density. Take $v_x$ to be the unit vector from the nearest point of the indicated convex hull toward $x$. The projection inequality gives $\lambda_x=d_x$ and the distance is positive because $x$ uniquely maximizes the scalar product with itself. We have
\[
 q_x=\frac1{2\pi}\int_\R\prod_i(1+v_{x,i}^2 t^2)^{-1}\,dt
          \ge \frac1{2\pi}\int_\R e^{-t^2}\,dt .
\]
For the Hamming assertion, $v_x=x/\sqrt k$ already gives $\lambda_x\ge2\alpha\sqrt k$ for $0<\alpha\le1/2$. The one-element family is immediate.
\end{proof}

\section{Upper bounds for this construction}\label{Cut-layers:sec:sharp}
Write $u_x=2\lambda_x q_x/W$ for the guaranteed normalized width. Integration by parts on the two half-spaces gives the vector identity
\begin{equation}\label{Cut-layers:eq:score}
 2q_x v_x=\int \operatorname{sgn}\langle v_x,t\rangle\, b(t)f(t)\,dt .
\end{equation}
Thus all target normals, after multiplication by their section masses, are averages of the same bounded random vector with different signs. The next results concern widths certified in this manner. They also allow convex mixtures of the stated constructions with the same targets.

\begin{theorem}\label{Cut-layers:th:upper}
Fix $2\le s\le k/2$ and $p$. Take all size-$s$ shores containing $p$ as targets. For arbitrary densities and normals as in Section~\ref{Cut-layers:sec:gap}, the arithmetic mean of $u_x$ is at most $C/(k\sqrt{s})$. Hence if the construction is applied separately at each pivot, counting only its target widths, the mean width on the full layer is at most $C\sqrt{s}/k^2$ after a common normalization by half the total incidences.
\end{theorem}
\begin{proof}\label{argument:Cut-layers:th:upper}
The balance equations force all nonpivot weights equal, by exchanging two nonpivot indices. Their common value is $W/(2(k-s))$. Let $I$ be the $s-1$ nonpivot members of the positive shore of $x$, and $J$ the $k-s$ other nonpivot indices. For each $i\in I,j\in J$ the competitor exchanging them gives
$\lambda_x\le2(v_{x,i}-v_{x,j})$. Average over the exchange and use \eqref{Cut-layers:eq:score} to obtain
\[
                W u_x\le 2\E_f|\overline b_I-\overline b_J| ,
\]
where bars denote arithmetic means. For fixed $t$ and uniform $I$, sampling without replacement bounds the expected absolute difference by the common weight times $C/\sqrt{s}$. Indeed the variance of the first mean is at most the squared weight divided by $s-1$ and its deviation from the population mean is multiplied by $(k-1)/(k-s)$ to give the difference. This proves the first assertion. A fraction $s/k$ of all size-$s$ cuts occurs at a given pivot below the middle, and the full layer occurs at equality. Averaging with the normalization weights proves the second.
\end{proof}

\begin{proposition}\label{Cut-layers:prop:pack}
If $m$ targets have $u_x\ge\epsilon$, then $\log m\le C/\epsilon^2$. Conversely for $0<\epsilon<c$ and $k\ge C'/\epsilon^2$, a choice of at most $k$ terminals realizes $\log m\ge c'/\epsilon^2$ at that width.
\end{proposition}
\begin{proof}\label{argument:Cut-layers:prop:pack}
Use the Hilbert space $L^2(f)$ and write $B_x=\langle b,x\rangle/W$. By \eqref{Cut-layers:eq:score}, $\|B_x-B_y\|_2\ge u_x$ for every other target.

For a single density the $B_x$ belong to the image of the unit ball by the operator with columns $b_i/\sqrt{Ww_i}$, omitting zero weights. Indeed take input coordinates $x_i\sqrt{w_i/W}$. Its squared Hilbert--Schmidt norm is at most one.

Let $\sigma_i$ be the singular values. Discard axes below $\epsilon/4$, losing at most $\epsilon/4$ in norm per point. The remaining $l\le16/\epsilon^2$ coordinates contain an $\epsilon/2$-separated set. Balls of radius $\epsilon/4$ around these points have disjoint interiors and lie in twice the retained ellipsoid. If $l>0$ volume comparison gives
\[
               m\le\prod_{i=1}^l(8\sigma_i/\epsilon)
                 \le (8/(\epsilon\sqrt l))^l
                 \le \exp(C/\epsilon^2).
\]
For $l=0$ at most one point is possible. For mixtures use $0\le u_x\le1$. Some component gives width at least $\epsilon/2$ to at least $\epsilon m/2$ targets by averaging. Apply the single-density bound to them.

Conversely take an even number of terminals of order $\epsilon^{-2}$ with a sufficiently small coefficient. Greedy deletion of Hamming balls of relative radius $1/4$ about each selected balanced vector and its negative leaves a code of exponential size in that number, since the binary entropy of $1/4$ is less than one. Theorem~\ref{Cut-layers:th:score} gives the claimed width.
\end{proof}

The construction gives a lower bound on the full size-$s$ layer with the other entries fixed. The upper bound proved here uses the common density. In Part~IV we treat arbitrary correlations within a chamber construction and sum the bounds over intervals of sizes.

\begin{research}\label{question-3}
For a fixed $0<\lambda<1/2$, what is the least order of a single graph that admits independent variation on the whole layer $s=\lfloor\lambda k\rfloor$ at a constant fraction of the optimal width, while keeping all other values fixed? Can its logarithm be linear in $k$?
\end{research}

\clearpage
\endgroup
\begingroup
\def\theHsection{IV.\arabic{section}}
\def\theHmaintheorem{IV.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{IV.\arabic{figure}}
\def\theHtable{IV.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{IV.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{IV. Independent terminal cuts across a range of sizes}{chapterIV}
\phantomsection\label{part-Terminal-boxes}
\markboth{Eren Ercan}{Part IV}
\begin{center}
{\scshape Part IV}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Independent terminal cuts across a range of sizes\end{minipage}
\end{center}

\definecolor{teal}{HTML}{006A68}
\definecolor{rust}{HTML}{9F411E}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\Tr}{\mathcal T}
\newcommand{\sign}{\operatorname{sgn}}
\newcommand{\pf}[1]{\hyperref[Terminal-boxes:#1]{proof}}

\section{How many sizes can share a graph?}
For a capacitated undirected graph with $k$ terminals, $h(S)$ denotes the minimum capacity separating the terminals in $S$ from the others. All capacities are nonnegative. We count complementary cuts once. The tables with $\max h\le1$ form a section of the holographic entropy cone on $k-1$ parties \cite{avis}. A box in this section permits independent variation of every entry over its own interval, which may have length zero. For a size $s\le k/2$ let $w_s$ denote the mean of these lengths over cuts of size $s$.

Consider a way to produce such boxes. A vector $b$ of positive spoke weights assigns a star centre to the sign of $b\cdot y$ at terminal signs $y$. Two adjacent chambers of the hyperplanes $b\cdot y=0$ disagree on just one complementary cut. Join their centres by an edge. A change of that capacity then changes only that entry, provided the indicated minimizing shores persist. Section~\ref{Terminal-boxes:sec:network} gives the weights and the full class of constructions considered here.

\begin{maintheorem}\label{Terminal-boxes:th:interval}
For the chamber construction, allowing finite sums, arbitrary correlations and common normalization, and all $1\le m\le m+l-1\le\lfloor k/2\rfloor$,
\begin{equation}\label{Terminal-boxes:eq:main}
       \sup\ \sum_{s=m}^{m+l-1}\frac{w_s}{s}
       \ \asymp\ \frac1{k^2}\min\left\{\frac{l}{\sqrt m},
                                      \frac1{\sqrt m}+\frac1{\log k}\right\}.
\end{equation}
The constants are absolute and the graph for the lower bound has $2^{O(k^2)}$ vertices. Widths outside the indicated interval may be set to zero.
\end{maintheorem}

In particular the best mean width in a single size is of order $\sqrt s/k^2$. For $m\ge\log^2 k$ one can retain that order simultaneously on order $\sqrt m/\log k$ consecutive sizes if they are available. When $m$ is smaller, just one size already gives a constant fraction of the entire weighted sum starting at $m$.

\begin{maintheorem}\label{Terminal-boxes:th:means}
Among boxes from the same construction, the largest common side is of order $k^{-2}\log^{-2} k$. The largest arithmetic mean width and the largest geometric mean width over the $2^{k-1}-1$ nonconstant complementary cuts are both of order $k^{-3/2}\log^{-1} k$.
\end{maintheorem}

The constructions give lower bounds in the full cone. The upper estimates use the relation between chamber capacities and terminal incidences. In particular the geometric mean assertion bounds individual boxes in this family.

\setcounter{tocdepth}{1}
\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\
\midrule
Intervals & Theorem~\ref{Terminal-boxes:th:interval}. Upper bound in Section~\ref{Terminal-boxes:sec:upper}, matching graphs in Section~\ref{Terminal-boxes:sec:attain}.\\
All sizes & Theorem~\ref{Terminal-boxes:th:means}. The harmonic sum and binomial weights give different orders, Section~\ref{Terminal-boxes:sec:all}.\\
Measures on the orthant & Theorem~\ref{Terminal-boxes:th:trace}, \pf{pf:trace}. One-sided derivative bounds control a sum of traces without any local density assumption.\\
Random order & Lemma~\ref{Terminal-boxes:lem:chain}. Charge a near tie to one terminal, then count visits along the growing shore.\\
\bottomrule
\end{tabularx}
\end{center}

\section{A trace inequality for weighted majorities}\label{Terminal-boxes:sec:trace}
Write $B=\sum_i b_i$, $W=B-\max_i b_i$. For a uniformly chosen $s$-set $U$ use $y_i=1-2\one_{\{i\in U\}}$ and $\phi_y=b\cdot y$. Denote the corresponding expectation by $\E_s$. Fix a nonnegative smooth even kernel $\rho$ of integral one supported on $[-1,1]$, and put $\rho_a(t)=a^{-1}\rho(t/a)$. For a nonnegative finite measure $M$ set
\[
                 \Tr_s(M)=\liminf_{a\downarrow0}
                      \int \E_s\rho_a(\phi_y)\dd M(b).
\]
For a continuous compactly supported density this averages its hyperplane integrals with the usual normal factor $1/\sqrt k$.

\begin{theorem}\label{Terminal-boxes:th:trace}
Suppose $M,P$ are nonnegative finite measures of compact support in the closed positive orthant of $\R^k$ and
\begin{equation}\label{Terminal-boxes:eq:deriv}
                 \partial_i M\le b_i P\qquad (1\le i\le k)
\end{equation}
as distributions on $\R^k$. Write $J=\int W\dd P$. For sufficiently large $k$,
\begin{align}
 \Tr_s(M)&\le \frac{C\sqrt s}{k^2}J,\qquad 1\le s\le k/2,\label{Terminal-boxes:eq:single}\\
 \sum_{s=m}^{\lfloor k/2\rfloor}\frac{\Tr_s(M)}s
       &\le\frac{C}{k^2}\left(\frac1{\log k}+\frac1{\sqrt m}\right)J .
                                                        \label{Terminal-boxes:eq:tail}
\end{align}
\end{theorem}

The difficulty is that the density can be concentrated much closer to a tie than any prescribed smoothing scale. We compare two sign tests in a vector field. Its divergence records the difference of the sharp and smoothed traces. Its size is controlled by the discrepancy of a random subset on the event between the two tests.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm,>=Latex]
\fill[teal!10] (.35,1.75) rectangle (6.15,2.75);
\draw[gray] (.35,1.75)--(6.15,1.75) (.35,2.75)--(6.15,2.75);
\draw[->] (.3,.32)--(6.45,.32) node[right] {$s$};
\draw[->] (.35,.28)--(.35,4.47);
\draw[MidnightBlue,thick] (.6,.55)--(1.25,1.08)--(1.9,1.87)--(2.55,2.02)--(3.2,2.19)--(3.85,2.60)--(4.5,3.4)--(5.15,3.67)--(5.8,4.1);
\foreach \x/\y in {.6/.55,1.25/1.08,4.5/3.4,5.15/3.67,5.8/4.1}{\fill[MidnightBlue] (\x,\y) circle(2pt);}
\foreach \x/\y in {1.9/1.87,2.55/2.02,3.2/2.19,3.85/2.6}{\fill[teal] (\x,\y) circle(2.6pt);}
\node[anchor=west] at (.46,4.05) {$b(U_s)$};
\node[anchor=east,teal] at (6.07,2.23) {$B/2\pm q/2$};
\draw[gray!45] (6.99,.04)--(6.99,4.47);
\node[anchor=west] at (7.3,4.12) {$D_i$ for eight of the small spokes};
\draw[->] (7.57,1.14)--(13.6,1.14);
\draw[thick,dashed,rust] (7.57,2.26)--(13.6,2.26) node[right] {$A$};
\foreach \i/\d in {1/.48,2/-.49,3/.7,4/1.71,5/.42,6/-.4,7/.17,8/-.59}{
\pgfmathsetmacro{\x}{7.36+.72*\i}
\draw[MidnightBlue,line width=2pt] (\x,1.14)--(\x,1.14+\d);
\ifdim \d pt <1.12pt \draw[teal,thick,->] (\x,2.24)--(\x,1.16+\d);\fi}
\node[anchor=west,teal] at (7.38,.19) {arrows have length $(A-D_i)_+$};
\end{tikzpicture}
\caption{Two estimates in the trace proof. On the left a random ordering gives only a bounded expected number of visits to the shaded strip. On the right a bound on $\sum |D_i|$ lets us choose $A$ with at least half the coordinates active. Truncation keeps the field nonnegative while each active derivative still detects the tie.}\label{Terminal-boxes:fig:visits}
\end{figure}

\subsection{An integral estimate on the smallest spokes}
First take smooth densities supported in the open orthant. Let $n=\lfloor k/4\rfloor$. Partition up to null sets by the indices $I$ of the $n$ smallest coordinates. Fix the other coordinates and put $q=\min_{j\notin I}b_j$. The free box is $(0,q)^I$, and
\begin{equation}\label{Terminal-boxes:eq:q}
              q\le C W/k,\qquad B\ge (k-n)q .
\end{equation}
For every nonnegative Lipschitz field $F$ on this box, integration by parts gives
\begin{equation}\label{Terminal-boxes:eq:parts}
          \int(-\operatorname{div}_I F)M
                    \le\int\sum_{i\in I} b_i F_i P .
\end{equation}
Here $M,P$ also denote densities and integration is in the free variables. The lower faces contribute zero and the upper faces have the favourable sign. With $\lambda=\log n/(2q)$ take
\[
                  F_i=\frac{\exp(-\lambda b_i)}
                                {\sum_{j\in I}\exp(-\lambda b_j)} .
\]
Since $\max F_i\le1/\sqrt n$, the negative divergence is $\lambda(1-\sum F_i^2)\ge\lambda/2$. Summing the resulting estimates over boxes gives
\begin{equation}\label{Terminal-boxes:eq:bulk}
                         \int\frac1q\dd M\le\frac{C J}{k\log k}.
\end{equation}
The use of the bottom quarter leaves many spokes at least $q$ even after deletion of half the terminals.

\section{Visits to a tie strip}\label{Terminal-boxes:sec:visits}
Write $L=\lfloor k/2\rfloor$. Given numbers $|\xi_i|\le1$, write $\bar\xi$ for their population mean and put
\[
                  Z_s(U)=\left|\frac1s\sum_{i\in U}\xi_i-\bar\xi\right|.
\]
The estimates below hold for every fixed $b$ in the open orthant. The same $\xi$ must be used throughout the sum over sizes.

\begin{lemma}\label{Terminal-boxes:lem:chain}
With $q$ as in~\eqref{Terminal-boxes:eq:q},
\begin{align}
 \sum_{s=m}^L\frac1s\,\E_s\!\left[
           \one_{\{|\phi_y|\le q\}}(1+\sqrt m\,Z_s)\right]
          &\le C/k,\label{Terminal-boxes:eq:walk}\\
 \E_s\!\left[\one_{\{|\phi_y|\le q\sqrt s\}}(1+\sqrt s\, Z_s)\right]
          &\le Cs/k .\label{Terminal-boxes:eq:once}
\end{align}
\end{lemma}
\begin{proof}\label{argument:Terminal-boxes:lem:chain}
On either event $b(U)\ge B/3$ for large $k$ by~\eqref{Terminal-boxes:eq:q}. Thus for each nonnegative $H$ supported on the event,
\begin{equation}\label{Terminal-boxes:eq:charge}
         \E_s H\le 3\sum_{p=1}^k\frac{b_p}B\frac{s}{k}
                                 \E_s[H\mid p\in U].
\end{equation}
Conditioned on $p\in U$, take $U_s$ to consist of $p$ and the first $s-1$ positions of a uniform permutation of the other terminals. Use this one ordering for every $s$.

The number $V$ of visits by $b(U_s)$ to the interval of length $q$ centred at $B/2$ has bounded second moment. Indeed up to size $L$, at least $k-n-L$ unused entries are at least $q$. The next increment therefore has conditional probability at least $1/4$ of being at least $q$. After the first visit two such increments force an exit. The waiting time, truncated at the last size, is dominated by the sum of two geometric waiting times of parameter $1/4$, with one extra visit allowed.

For the same ordering we have
\begin{equation}\label{Terminal-boxes:eq:doob}
                      \E\max_{m\le s\le L} Z_s(U_s)^2\le C/m .
\end{equation}
To see this, centre the other $N=k-1$ entries at their own mean and write $S_j$ for their first $j$ partial sum. Then $S_j/(N-j)$ is a martingale for $j<N$, since the next conditional mean is $-S_j/(N-j)$. Sampling without replacement gives $\E S_j^2\le Cj$ by expanding and using the negative pair covariance. Doob's square inequality through $h\le L-1$ gives $\E\max_{j\le h}|S_j|^2\le Ch$. On $2^a m\le s<2^{a+1}m$ divide this bound through $h=\min(2^{a+1}m,L-1)$ by $(2^a m)^2$ and sum in $a$. Restoring the pivot and the population mean changes each average by at most $4/s$, proving~\eqref{Terminal-boxes:eq:doob}.

In~\eqref{Terminal-boxes:eq:charge} the factor $s$ cancels the harmonic weight. The remaining expectation is bounded by $\E[V(1+\sqrt m\max Z_s)]$, bounded by Cauchy--Schwarz. This proves~\eqref{Terminal-boxes:eq:walk}. At one size discard the event after charging, then use~\eqref{Terminal-boxes:eq:doob} with $m=s$. This proves~\eqref{Terminal-boxes:eq:once}.
\end{proof}

\subsection{A positive field for the sharp trace}
\begin{proof}[Proof of Theorem~\ref{Terminal-boxes:th:trace}]\label{Terminal-boxes:pf:trace}
Use $\mathbb E_\nu$ for the unnormalized sum of the $\E_s$ with weights $1/s$ from $m$ through $L$, or for just $\E_s$ at one size. Let $h$ be the smoothing scale, $R$ a bound for the strip mass and $D$ a bound for its discrepancy, as follows.
\[
\begin{array}{c|ccc}
                    &h&R&D\\ \hline
     \text{sizes }m,\ldots,L &q&C/k&C/(k\sqrt m)\\
     \text{one size }s      &q\sqrt s&Cs/k&C\sqrt s/k
\end{array}
\]
Specifically, Lemma~\ref{Terminal-boxes:lem:chain} bounds $\E_\nu\one_{\{|\phi_y|\le h\}}$ by $R$ and $\E_\nu[\one_{\{|\phi_y|\le h\}} Z_s]$ by $D$. In a free box $h$ is constant under differentiation in every $i\in I$.

Let $H_a$ be the distribution function of $\rho_a$ and take $0<a<h$. Define
\[
       c_s=1-2s/k,\quad \beta_i(y)=\frac{y_i-c_s}{1-c_s^2},
       \qquad D_i=\E_\nu\big[\beta_i(y)(H_a(\phi_y)-H_h(\phi_y))\big].
\]
The centring has two uses. For any test vector $\xi$ as in Lemma~\ref{Terminal-boxes:lem:chain},
\begin{equation}\label{Terminal-boxes:eq:beta}
 \left|\sum_{i=1}^k\xi_i\beta_i(y)\right|
       =\frac{k}{2(1-s/k)}Z_s,\qquad
 \beta_i(y)y_i\ge\tfrac12,\qquad \sum_{i=1}^k\beta_i(y)y_i=k .
\end{equation}
The first identity follows by separating the sum on $U$. The last two follow from the values $k/(2s)$ on $U$ and $k/(2(k-s))$ elsewhere for the product. Use $\xi_i=\sign D_i$ on $I$ and zero elsewhere. Since the two distribution functions agree outside the strip,
\[
                         \sum_{i\in I}|D_i|\le kD .
\]
Let $A=4kD/n$ and take the field $F_i=(A-D_i)_+$. At least $n/2$ entries have $D_i<A$. Moreover $\sum F_i\le5kD$. Almost everywhere the divergence is obtained by differentiating only on active entries. By~\eqref{Terminal-boxes:eq:beta},
\begin{align*}
 -\operatorname{div}_I F
    &=\E_\nu\!\sum_{\substack{i\in I\\D_i<A}}
           \beta_i(y)y_i\big(\rho_a(\phi_y)-\rho_h(\phi_y)\big)\\
    &\ge \frac n4\,\E_\nu\rho_a(\phi_y)-C k R/h .
\end{align*}
The active set may depend on $b$ but the lower bound on each active coefficient holds for every sign vector. This is why taking the positive part is harmless.

Combine~\eqref{Terminal-boxes:eq:parts} and~\eqref{Terminal-boxes:eq:q} and sum over the boxes. Since $\sum b_iF_i\le5qkD\le CWD$, we obtain
\begin{equation}\label{Terminal-boxes:eq:bound}
                \int_{\{q>a\}}\E_\nu\rho_a(\phi_y)\dd M
                    \le C\left(\frac{D}{k}J+
                                        \int\frac{R}{h}\dd M\right).
\end{equation}
The right side is at most $C J k^{-2}(m^{-1/2}+1/\log k)$ in the first row by~\eqref{Terminal-boxes:eq:bulk}, and at most $C J\sqrt{s}/k^2$ in the second.

In~\eqref{Terminal-boxes:eq:bound} one initially integrates on the left only over $q>a$, so the prescribed smoothing scale always exceeds $a$. This is a union of whole free boxes. To justify the assertion for general measures, smooth both by the same nonnegative probability kernel supported in $[\delta,2\delta]^k$. Then
\[
        \partial_i M_\delta\le (b_iP)*\chi_\delta
                                  \le b_i P_\delta ,
\]
where the second inequality uses the positive translation. The smoothed measures have compact support inside the open orthant and $J_\delta\to J$. The order statistic $q$ is continuous. Lower semicontinuity applied to~\eqref{Terminal-boxes:eq:bulk} gives $\int q^{-1}\dd M\le CJ/(k\log k)$, with infinite integrand at $q=0$. For fixed $a$, the left integral in~\eqref{Terminal-boxes:eq:bound} over the open set $q>a$ passes by the same lower semicontinuity, using the bounds already obtained for the right side. Finally
\[
                \frac{M\{q\le a\}}a\le\int_{\{q\le a\}} q^{-1}\dd M
                                                 \longrightarrow0.
\]
Thus the omitted part contributes $o(1)$ for fixed $k$, including all harmonic weights. Taking lower limits for the finite list proves both claims.
\end{proof}

\section{A graph with one varying edge group per cut}\label{Terminal-boxes:sec:network}
We specify the chamber construction in a form allowing several parameter spaces. On a bounded rectangular open box in $g\in\R^k$ put $b=g+z$, with $b$ positive there, for a fixed translation $z$. One may integrate over a further bounded parameter with the translation depending on it. Assume all these data are measurable with uniformly bounded $b$ and use a finite measure on the extra parameter space. Use a nonnegative Lipschitz density $\psi$ on the closed box vanishing on the lower faces and an integrable $P\ge0$ with
\[
                     \partial_{g_i}\psi\le b_i P .
\]
For integration over further parameters assume integrability of the densities, first derivatives and boundary traces, and use the following rules on each slice. Sum corresponding weights for the same chamber signs and facets. There are only finitely many possible signs and adjacencies. In particular this integration requires only a finite graph.

Choose one sign vector $x$ per nonconstant complementary pair. Cut the box by all the hyperplanes $\phi_x=b\cdot x=0$. Take one vertex per full chamber $C$ and join chambers along each common interior facet $F$ on the plane of $x$. Its weight is
\begin{equation}\label{Terminal-boxes:eq:edge}
                (k-\theta_F)a_F,\qquad
           a_F=\frac1{\sqrt k}\int_F\psi\dd\sigma,\qquad
                          0\le\theta_F\le2 .
\end{equation}
The edge from terminal $i$ to $C$ has weight
\[
       \int_C(Pb_i-\partial_{g_i}\psi)\dd g+
               \int_{\partial C\cap\{g_i\ \text{at its upper endpoint}\}}
                                    \psi\dd\sigma .
\]
These edges stay fixed. We allow finite sums using disjoint hidden vertices, and a common scaling so that all the tables used have maximum at most one. The box uses any subintervals of the independent decreases.

\begin{lemma}\label{Terminal-boxes:lem:optimal}
At signs $y$, the chamber assignment $\sign\phi_y$ minimizes the cut and the value is
\begin{equation}\label{Terminal-boxes:eq:cost}
         h(y)=\frac12\int P(B-|\phi_y|)\dd g
                  -\sum_{F\subset\{\phi_y=0\}}\theta_F a_F .
\end{equation}
\end{lemma}
\begin{proof}\label{argument:Terminal-boxes:lem:optimal}
For arbitrary chamber signs $u$ let $\Delta_F u$ be the jump towards increasing $\phi_x$. By integration by parts the total terminal incidence is $\int PB$ and the sum over terminal edges of capacity times the product of endpoint signs is
\[
                  \int P\phi_y u+\sum_{x,F}a_F\langle x,y\rangle\Delta_Fu .
\]
The terminal cut cost is half the difference. Add the hidden cost $\frac12\sum_F(k-\theta_F)a_F|\Delta_F u|$. The integral is at most $\int P|\phi_y|$. When $x\ne\pm y$ the inner product has modulus at most $k-2$, so the hidden cost covers the jump. On a facet of $y$ the largest saving is $\theta_F a_F$. The indicated signs attain all bounds simultaneously. For constant terminal signs the minimum is zero directly.
\end{proof}

\section{Upper bounds for independent widths}\label{Terminal-boxes:sec:upper}\label{argument:Terminal-boxes:th:interval}
Push the densities $\psi,P$ forward to $b$ and sum over parameters and copies. Call the resulting measures $M,P$, incorporating the scale in both. Zero extension contributes a nonpositive derivative on each upper face and no derivative on the lower faces. Hence~\eqref{Terminal-boxes:eq:deriv} holds. On every slice the trace on a nonconstant plane is the sum of the corresponding $a_F$. Indeed for a fixed hyperplane, integrate first in one coordinate, using its coefficient of modulus one. The endpoints of integration meet a tie only on a null set of the other coordinates. Continuity gives the trace formula and the normal factor in~\eqref{Terminal-boxes:eq:edge}. Fatou's lemma suffices after integrating the other parameters, giving
\begin{equation}\label{Terminal-boxes:eq:width}
                                w_s\le 2\Tr_s(M).
\end{equation}

For independent uniform signs $y$ we have $\E|\phi_y|\le\sqrt{B\max_i b_i}$ and thus $(B-\E|\phi_y|)/2\ge W/4$. Every permitted member retains at least $1-2/k$ of each edge weight at $\theta=0$. Averaging~\eqref{Terminal-boxes:eq:cost} at that corner and using the normalization of any member yields
\[
                              (1-2/k)J\le4 .
\]
Consequently~\eqref{Terminal-boxes:eq:tail} gives the second bound in the minimum of~\eqref{Terminal-boxes:eq:main}. Summing~\eqref{Terminal-boxes:eq:single} gives the first. The trace argument permits arbitrary dependence between the spokes and arbitrarily sharp concentration in a translation parameter.

\section{Attaining the interval bound}\label{Terminal-boxes:sec:attain}
For each pivot $p$ use $0<g_i<1$, $0<t<k$ and $b=g+t e_p$, integrating over $t$. Set
\[
              d=\lceil\log(2k)\rceil+4,\quad
              f(g)=\prod_{i=1}^k d g_i^{d-1},\quad
              S=\sum_i g_i,\quad \mu=\frac{d}{d+1}.
\]
Under $f$, a coordinate has mean $\mu$ and variance at most $1/d^2$. For $g_*=\min_i g_i$ the union bound $\Pr(g_*<v)\le kv^d$ for $0<v<1$ gives $\E g_*^{-2}=O(1)$ by integrating $\min(1,k u^{-d/2})$ over $u\ge1$.

In the construction for an interval starting at $m$, use
\begin{equation}\label{Terminal-boxes:eq:peak}
          \psi=f(g)\exp\!\left(-\frac{d}{\sqrt m}|t-S+2\mu m|\right),
                  \qquad P=2d\psi/g_*^2 .
\end{equation}
Indeed $\partial_i\psi\le2d\psi/g_i\le b_i P$. The integral in $t$ of the exponential factor is at most $2\sqrt m/d$. Since $B\le2k$, the total terminal incidence summed over all $k$ pivots is at most $C k^2\sqrt m$. Use this last quantity as a common divisor.

Fix a shore $U$ of size $s\in[m,m+\sqrt m/d]$ with $s\le k/2$. For $p\in U$ the tie is at
\[
                       t=S-2\sum_{i\in U}g_i .
\]
It is in $(0,k)$ with probability at least $1/2$, by comparison with the identically distributed sum of $s$ other coordinates and continuity. Also
\[
               \left|\sum_{i\in U}g_i-\mu s\right|\le 3\sqrt{s}/d
\]
with probability at least $8/9$. On the intersection the exponent in~\eqref{Terminal-boxes:eq:peak} is bounded in modulus by an absolute constant. Integration in $t$ on the plane replaces the trace by evaluation at this tie, since its coefficient has modulus one. The available mass per participating pivot is therefore bounded below by an absolute constant. Varying $\theta_F$ from zero to one on just the designated planes gives simultaneous widths at least $cs/(k^2\sqrt m)$.

There are $\min(l,1+\lfloor\sqrt m/d\rfloor)$ such sizes in the requested interval. Summing their widths divided by $s$ proves the lower estimate in Theorem~\ref{Terminal-boxes:th:interval}. At the middle size either orientation may be used. Each pivot uses a subset of the chambers of at most $2^{k-1}-1$ hyperplanes in $k$ dimensions, with signs determined by $b$. Adding one plane at a time gives the usual bound $\sum_{j=0}^k\binom{2^{k-1}-1}j$ by counting split chambers on that plane. This proves the asserted graph size.

\section{The common side and the mean widths}\label{Terminal-boxes:sec:all}
\begin{proof}[Proof of Theorem~\ref{Terminal-boxes:th:means}]\label{argument:Terminal-boxes:th:means}
Start~\eqref{Terminal-boxes:eq:tail} at $\lceil\log^2 k\rceil$. The sum of the reciprocal sizes from there to $L$ is of order $\log k$, so the common width is $O(1/(k^2\log^2 k))$. A uniform nonconstant complementary cut has each size with probability at most $C/\sqrt k$ by the central binomial estimate. The sizes below the starting index have exponentially small total probability by the binomial tail bound. Since $s\le k/2$, the same weighted sum bounds the arithmetic mean by $C/(k^{3/2}\log k)$. This also bounds the geometric mean.

For a common width use the parameters of Section~\ref{Terminal-boxes:sec:attain} with
\[
                \psi=\frac{f(g)}{1+|t-S|},\qquad P=2d\psi/g_*^2.
\]
The derivative test holds as before. The $t$ integral of the factor is $O(\log k)$, so the combined terminal incidence is $O(k^2\log^2 k)$. At a fixed $g$ take the shore of smaller $g$-weight. Write $r$ for its cardinality and $u$ for its weight. Every pivot on that shore has its tie at $S-2u$, up to null sets. The combined mass before integration against $f$ is $r/(1+2u)\ge1/3$. This proves the common lower bound.

For a large geometric mean instead use $\psi=f(g)\exp(-t/\sqrt k)$ with the same rule for $P$. The total incidence is $O(k^{5/2}\log k)$. Write $a=|\sum_i y_i|$. The random sum $g\cdot y$ has mean of magnitude at most $a$ and variance at most $k$. With probability at least $3/4$ its magnitude is at most $a+2\sqrt k$. At least $(k-a)/2$ pivots on the lighter shore give a tie at this magnitude, giving width at least
\[
                    \frac{c(1-a/k)e^{-a/\sqrt k}}{k^{3/2}\log k}
\]
for every nonconstant complementary cut. Under the uniform law on those cuts, $\E a/\sqrt k$ is bounded by the second moment. Also $\E[-\log(1-a/k)]$ is bounded by splitting at $a=k/2$ and using exponential decay above that point. Taking logarithms gives the claimed geometric mean. All decreases in both constructions can use $0\le\theta_F\le1$.
\end{proof}

\begin{research}\label{question-4}
Let $\mathcal H_k$ be the section consisting of all undirected terminal cut tables with maximum at most one. Does there exist an absolute $c>0$ such that for every sufficiently large $k$ this section contains a box of common side $c/(k^2\log k)$? Theorem~\ref{Terminal-boxes:th:means} rules out obtaining that side by superposing the chamber constructions of Section~\ref{Terminal-boxes:sec:network}.
\end{research}
\endgroup
\par\medskip

\par\Needspace{7\baselineskip}

\end{document}